\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[final]{microtype}
\usepackage[a4paper,textwidth=157mm,textheight=235mm,headheight=14pt,headsep=16pt,centering]{geometry}
\usepackage{amssymb,mathtools,booktabs,array,enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage{xcolor}
\definecolor{ink}{HTML}{183B50}
\definecolor{sea}{HTML}{16625D}
\definecolor{mist}{HTML}{EFF5F6}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={The generalized Fermat equation of signature (2,3,93)},pdfauthor={Santiago Pineda Montoya}}
\newtheorem{mainthm}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}

\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\ee}{\varepsilon}

\newcommand{\cl}[1]{\mathrm{#1}}
\newcommand{\pone}{\mathrm{P1}}
\newcommand{\ptwo}{\mathrm{P2}}
\newcommand{\pthree}{\mathrm{P3}}
\newcommand{\qthree}{\mathrm{Q3}}
\DeclareMathOperator{\Jac}{Jac}
\DeclareMathOperator{\Sel}{Sel}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\disc}{disc}
\DeclareMathOperator{\rank}{rank}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\sref}[1]{\S\ref{#1}}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\numberwithin{equation}{section}
\setlist[enumerate]{leftmargin=2.1em,label=\textup{(\roman*)},itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\hypersetup{bookmarksdepth=2}
\title[The generalized Fermat equation of signature $(2,3,93)$]{The generalized Fermat equation of signature $(2,3,93)$}
\author{Santiago Pineda Montoya}
\address{Departamento de Matem\'aticas, Facultad de Ciencias, Universidad Nacional de Colombia, Medell\'in 050034, Colombia}
\email{sapinedamo@unal.edu.co}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\date{December 15, 2026}
\subjclass[2020]{Primary 11D41, 11G30. Secondary 11G10, 11Y50, 14G05}
\keywords{Generalized Fermat equation, hyperelliptic curve, $2$-descent, Selmer group, local division}
\begin{document}
\begin{abstract}
We determine the primitive integer solutions of $x^2+y^3=w^{93}$ with
$xyw\ne0$. They are $(3,-2,1)$ and $(-3,-2,1)$. Equivalently, we
settle the case of $x^2+y^3=z^{31}$ in which $z$ is an integer cube.

We combine a modular comparison at exponent $31$ with a parametrisation
of a square as a sum of two cubes. Frobenius traces restrict the unit
exponent in a factorisation over $\mathbb Q(\sqrt3)$. The remaining
square conditions lead to two genus-seven curves, each of which has
only its point at infinity over $\mathbb Q$.

On each Jacobian we compute one $2$-adic half of a point class. A calculation
in the Picard group of a model with singular special fibre at $2$ extends
the resulting obstruction to every depth in the residue disc at infinity.
The two Jacobians have $2$-Selmer dimensions $4$ and $3$, respectively.
The proof requires neither a Mordell--Weil basis nor an analytic hypothesis.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}\label{intro}
The identity $3^2+(-2)^3=1$ supplies two solutions of
$x^2+y^3=w^n$ for every positive exponent $n$, one for each sign of
$x$. For $n=93$ we ask whether a solution in coprime nonzero integers
can have $w\ne1$, or whether another pair can give $w=1$.
The factorisation $93=3\cdot31$ brings two different
descriptions of the same triple into play.

\subsection{The equation and the main result}
Throughout, the unknowns $x,y,w$ are signed integers. For an integer
$n\ge7$ we consider
\begin{equation}\label{general}
 x^2+y^3=w^n,\qquad xyw\ne0,\qquad \gcd(x,y,w)=1 .
\end{equation}
We call the last condition primitivity. In \eqref{general} a prime
dividing two entries divides the third, so the entries are pairwise
coprime. The inequality $1/2+1/3+1/n<1$ puts every fixed exponent in
this range under the finiteness theorem of Darmon and Granville
\cite[Theorem~2]{DG}. Our first result gives the list at exponent $93$.

\begin{mainthm}\label{A}
The solutions of \eqref{general} with $n=93$ are exactly
\[
                   (x,y,w)=(3,-2,1),\quad(-3,-2,1).
\]
Equivalently, the primitive solutions of $x^2+y^3=z^{31}$ with
$xyz\ne0$ and $z$ an integer cube are $(x,y,z)=(\pm3,-2,1)$.
\end{mainthm}

The substitution $z=w^3$ preserves the sign and prime divisors of
the final entry. It is a bijection from the integers to the integer
cubes. This explains the precise scope of the second formulation.
A test that records only the class of $z$ modulo cubes at each prime
must retain the class of $1$, because it occurs for both known triples.
To distinguish different cubes we use the additional data in a
parametrisation of the two summands of $x^2$.

\subsection{Two uses of the exponent}
Freitas, Naskr\k{e}cki and Stoll \cite{FNS} attach an elliptic curve
to a primitive solution at prime exponent and compare its torsion
representation with those of a short list of elliptic curves. At
exponent $31$ their results give the six comparisons in
Proposition~\ref{six}. We need the reduction to this list and its
local restrictions at $3$. The computation of rational points for
other exponents in \cite{FNS} plays no role here.

The second description is $x^2=(-y)^3+(w^{31})^3$. In their work
on exponent $15$, Siksek and Stoll \cite[Theorem~2.1]{SS} use the
parametrisation of a square as a sum of two cubes recorded in
\cite[Theorem~14.3.1]{Cohen}. Their quartic power condition has
exponent five. In the present problem the corresponding exponent
is $31$. A factorisation over $\Q(\sqrt3)$ introduces a unit whose
exponent is determined only modulo $31$. At each auxiliary prime
we evaluate the Frobenius trace and the unit constraint on the
same pair of parameters. Intersecting the resulting sets of exponents
leaves just two types of square condition.

\subsection{The two curves}
The two types arise from the even and odd terms in a binomial
expansion. To state the rational-point result, define the monic
polynomials of degree fifteen
\begin{align}
 f_+(X)&=4^{-15}\sum_{j=0}^{15}\binom{31}{2j}3^j(3+4X)^{15-j},\label{fplus}\\
 f_-(X)&=\frac{1}{31\cdot4^{15}}\sum_{j=0}^{15}\binom{31}{2j+1}3^j(3+4X)^{15-j}.\label{fminus}
\end{align}
For each sign let $C_\pm$ be the smooth projective curve over $\Q$
with affine equation $Y^2=f_\pm(X)$, let $\infty_\pm$ be its point
at infinity and write $J_\pm=\Jac(C_\pm)$. We prove separability and
compute the common root field in \sref{field}.

\begin{mainthm}\label{B}
Both curves have genus seven, and
\[
 C_+(\Q)=\{\infty_+\},\qquad C_-(\Q)=\{\infty_-\}.
\]
\end{mainthm}

The idea of testing successive local divisions of a point class comes
from Stoll's Selmer group Chabauty method
\cite[Theorem~2.6 and \S3]{Chab}. For our curves the point class
itself can be a double locally. The decisive information comes from
a divisor class whose double is the class of a local point over $X=1/4$ and its translates by local
$2$-torsion. We prove the required comparison for all points close to
infinity directly on a model over the ring $\Z_2$ of $2$-adic integers.

\subsection{Selmer groups and ranks}
For an abelian variety $J$ over $\Q$, let $J[2]$ denote the kernel
of multiplication by two. For $k=\Q$ or a completion $\Q_v$ at a
place $v$ of $\Q$, write $H^1(k,J[2])$ for first Galois cohomology.
The connecting map for multiplication by two induces the Kummer
injection
\[
 \delta_k\colon J(k)/2J(k)\hookrightarrow H^1(k,J[2]).
\]
The group $\Sel_2(J/\Q)$ consists of the global cohomology classes
whose restriction at each $v$ belongs to the image of $\delta_{\Q_v}$.
We use the explicit odd-degree description in \cite[\S4]{Stoll}.
All dimensions of Selmer groups and spaces of square classes are
over the field $\F_2$ of two elements.

\begin{mainthm}\label{C}
Both Jacobians have trivial rational $2$-torsion. Their Selmer
dimensions and Mordell--Weil rank bounds are
\[
\begin{array}{c@{\qquad}c}
 \dim\Sel_2(J_+/\Q)=4,&\rank J_+(\Q)\le4,\\
 \dim\Sel_2(J_-/\Q)=3,&\rank J_-(\Q)\le3 .
\end{array}
\]
\end{mainthm}

The proof of Theorem~\ref{A} needs only the part of
Theorem~\ref{B} concerning points with negative $2$-adic valuation
of $X$. Theorem~\ref{C} uses a separate local basis computation.
Thus the integer classification can be checked without first
determining either Selmer group exactly.

\section{Proof strategy \& dependencies}\label{strategy}
For a putative solution at exponent $93$, set $z=w^3$ and $W=w^{31}$.
We will keep both equations
\begin{equation}\label{two}
              x^2+y^3=z^{31},\qquad x^2=(-y)^3+W^3
\end{equation}
throughout the integer descent. Lower-case $x,y$ refer to
the original integers, while $X,Y$ are coordinates on the auxiliary
curves. For a prime $\ell$ we write $\F_\ell$ for the residue field,
$\Q_\ell$ for the completion, $\Z_\ell$ for its ring of integers and
$v_\ell$ for the valuation with $v_\ell(\ell)=1$. For a prime $q$ of
good reduction of an elliptic curve $E$ we put
$a_q(E)=q+1-\#E(\F_q)$.

\subsection{From two parameters to one rational point}
The parametrisation in \sref{quartic} expresses $x$ as a sextic
and the two cube bases as quartics in a coprime pair $(s,t)$.
Scaling the pair modulo an auxiliary prime preserves the trace of
the associated elliptic curve and cancels in the quotient of the
conjugate quadratic factors of the quartic. We can therefore impose
both tests on a projective line. The quadratic twist must remain
fixed as the prime varies. Otherwise the local tests could select
different global comparisons.

The surviving factorisations have a base $a+b\sqrt3$ with integral
coefficients of opposite parity. When $b\ne0$ the relevant
coefficient of its $31$st power supplies a rational point with
\[
       X=\frac{a^2-3b^2}{4b^2},\qquad v_2(X)=-2-2v_2(b).
\]
Thus the denominator identifies the precise part of the curve
that matters. When $b=0$ this substitution is undefined, and
the original quartics must be evaluated separately.

\subsection{Why a single local half suffices}
Fix one sign and temporarily write $C,J,\infty$ for its curve,
Jacobian and point at infinity. A half of a class $D$ is a class
$D^\prime$ with $2D^\prime=D$. In \sref{half} we construct a point $P_*$ above
$X=1/4$ and a half $B_*$ of $[P_*-\infty]$ over $\Q_2$.
The geometric step is Proposition~\ref{disc}. For each local point
$P$ with $v_2(X(P))=-2\nu<0$, where $\nu$ is a positive integer, it gives
\[
          [P-\infty]\in 2^\nu\bigl(B_*+2J(\Q_2)\bigr).
\]
The sign of the chosen half is immaterial in this coset because
$B_*-(-B_*)=2B_*$. To exploit this relation we need to recognise rational doubles from
their local images and to account for the ambiguity of a local half.
The two linear independence tests in Proposition~\ref{separate}
do exactly this. In the last division, a linear functional vanishes
on the possible global classes and on all local $2$-torsion classes
but takes the value one on $B_*$. This is the contradiction used in
Proposition~\ref{negative}.

\subsection{How the results depend on one another}
Figure~\ref{dependencies} separates the integer reduction from the
analysis of the two curves. The two arguments first meet in the proof
of Theorem~\ref{A}. The lower right branch uses the local coordinates
of \sref{binary} and the closed points in \sref{selmer}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,
 block/.style={draw=ink!65,rounded corners=2pt,fill=mist,align=center,
    text width=4.36cm,minimum height=1.30cm,inner sep=3pt,font=\small},
 shared/.style={block,text width=9.31cm},
 conn/.style={->,line width=.65pt,draw=ink!85},
 done/.style={block,draw=sea,fill=sea!6}]
\node[block] (p) at (0,0) {\textbf{Two equations}\\Traces and quartics\\\S\S\ref{mod}--\ref{quartic}};
\node[shared] (g) at (7.425,0) {\textbf{Root field and global descent}\\Signs restrict the candidates to a space\\of dimension seven (\S\S\ref{field}--\ref{global}).};
\node[block] (s) at (0,-1.94) {\textbf{Unit exponents}\\Intersect the local sets\\for a fixed twist (\sref{sieve}).};
\node[shared] (loc) at (7.425,-1.94) {\textbf{Local square classes at two}\\Compute a half, the torsion classes and\\the images of all seven units (\S\S\ref{half}--\ref{binary}).};
\node[block] (a) at (0,-3.88) {\textbf{Square conditions}\\A point with $v_2(X)<0$\\or $b=0$ (\sref{binom})};
\node[block] (b) at (4.95,-3.88) {\textbf{Disc at infinity}\\Exclude every finite\\depth (\sref{division}).};
\node[block] (c) at (9.90,-3.88) {\textbf{Integral classes}\\Exclude the four residue\\classes (\sref{finish}).};
\node[done] (u) at (0,-5.82) {\textbf{Theorem \ref{A}}\\Integer triples\\$(\pm3,-2,1)$};
\node[done] (v) at (4.95,-5.82) {\textbf{Theorem \ref{B}}\\Only infinity on\\each curve};
\node[done] (w) at (9.90,-5.82) {\textbf{Theorem \ref{C}}\\Selmer dimensions\\$4$ and $3$ (\sref{selmer})};
\draw[conn] (p)--(s);
\draw[conn] (s)--(a);
\draw[conn] (g)--(loc);
\draw[conn] (b.north|-loc.south)--(b.north);
\draw[conn] (c.north|-loc.south)--(c.north);
\draw[conn] (a)--(u);
\draw[conn] (b.south west)--(u.north east);
\draw[conn] (b)--(v);
\draw[conn] (c.south west)--(v.north east);
\draw[conn] (loc.east) -- ++(.38,0) |- (w.east);
\end{tikzpicture}
\caption{Logical dependencies. The exact Selmer calculation uses the
local and global square classes independently of division in the disc.}
\label{dependencies}
\end{figure}

\subsection{Scope of the computations}
The finite calculations consist of enumerations over projective lines,
polynomial and quotient-ring arithmetic, and linear algebra over
$\F_2$. Section~\ref{code} describes the checks and their input data.
The two passages to unbounded sets require arguments of a different
kind. Homogeneity and coprimality ensure that every integer solution
occurs in the enumerations. A calculation with line bundles in
\sref{division} treats every depth in the disc at infinity.

\section{The modular comparison at 31}\label{mod}
Fix a solution of \eqref{general} with $n=93$, and retain $z=w^3$
and $W=w^{31}$ from \eqref{two}. We first use the equation with
exponent $31$. It supplies a reference curve and one quadratic twist
that must work simultaneously at all auxiliary primes. We will use
the sign of the trace for this fixed twist when its square leaves
too many possibilities.

\subsection{The six possibilities}
For an elliptic curve $E/\Q$ write $E[31]$ for its geometric
$31$-torsion, viewed as a two-dimensional $\F_{31}$-vector space
with the action of $\operatorname{Gal}(\overline{\Q}/\Q)$.
Following \cite[\S 2]{FNS}, we take the Frey curve
\[
 F_{x,y}\colon\quad v^2=u^3+3yu-2x.
\]
The short Weierstrass formulas \cite[III, \S 1]{AEC} yield
\begin{align*}
 c_4&=-48(3y)=-144y, & c_6&=-864(-2x)=1728x,\\
 \Delta&=-16\bigl(4(3y)^3+27(-2x)^2\bigr)=-1728z^{31},
 & j&=c_4^3/\Delta=1728y^3/z^{31}.
\end{align*}
In particular $z\ne0$ ensures nonsingularity. Our twist
$F_{x,y}^{(d)}$ for $d\in\Q^\times$ has coefficients $3d^2y,-2d^3x$.
For the comparison curves we use Cremona's labels and coefficients
\cite{Cremona}, listed in the order $a_1,a_2,a_3,a_4,a_6$ of the model
\[
 v^2+a_1uv+a_3v=u^3+a_2u^2+a_4u+a_6.
\]

\begin{prop}\label{six}
After a choice of sign for $x$, there exist $d\in\{1,2,3,6\}$ and
a curve $E$ in the table below such that
$F_{x,y}^{(d)}[31]\simeq E[31]$ as Galois modules.
The column $i_3$ refers to \cite[Table~2]{FNS}, with the row
numbering of arXiv:1703.05058v3.
\[
\begin{array}{@{}lcrr@{}}
\toprule E &(a_1,a_2,a_3,a_4,a_6)&i_3&z\bmod 3\\
\midrule
\cl{54a1} &(1,-1,0,12,8)&4,7&-1\\
\cl{96a1} &(0,1,0,-2,0)&1&0\\
\cl{288a1}&(0,0,0,3,0)&2,6,8&\pm1\\
\cl{864a1}&(0,0,0,-3,6)&4,7&-1\\
\cl{864b1}&(0,0,0,-24,48)&3,5&1\\
\cl{864c1}&(0,0,0,24,-16)&3,5&1\\
\bottomrule
\end{array}
\]
\end{prop}
\begin{proof}
The substitution $(a,b,c,p)=(x,y,z,31)$ in \cite{FNS} satisfies
$abc\ne0$ and $\gcd(a,b,c)=1$ because $w$ and $z$ have exactly the
same prime divisors. Irreducibility follows from
\cite[Proposition~2.4]{FNS} since $31\ge11$. Thus
\cite[Lemma~2.3]{FNS} gives a twist by one of
$\pm1,\pm2,\pm3,\pm6$ and seven possible curves, the six displayed
above and $\cl{27a1}$. The isomorphism for $\cl{27a1}$ would give
one of the two pairing types in \cite[Lemma~6.1(1)]{FNS}. That
lemma applies since $31\ge17$ and $31\equiv1\bmod3$ and forces
$y=0$. This removes $\cl{27a1}$.

For the remaining possibilities use \cite[Tables~2 and~3]{FNS}.
Only their restrictions modulo $3$ are needed. In the eight rows
of Table~2 the pairs $(x^2,y)\bmod3$ are, in order,
\[
 (1,-1),\ (0,\pm1),\ (0,1),\ (0,-1),\
 (1,0),\ (1,0),\ (1,1),\ (1,1).
\]
Adding the two coordinates gives $z\bmod3$ because
$z\equiv z^{31}=x^2+y^3\equiv x^2+y\bmod3$. Grouping the rows
by the curve in Table~3 gives the last column of our table. Finally
$F_{-x,y}^{(-d)}=F_{x,y}^{(d)}$ by the two coefficients. We can
replace $(x,d)$ by $(-x,-d)$ once if $d<0$, leaving $z$ unchanged.
\end{proof}

\subsection{Necessary tests at a prime}
We extract a numerical condition even at primes of bad reduction
of the Frey curve. Throughout this subsection $q$ is a prime with
$q\nmid186=2\cdot3\cdot31$. All six curves have good reduction at
$q$. For instance, their discriminants in table order are
\[
 -2^3 3^9,\quad 2^6 3^2,\quad -2^6 3^3,\quad
 -2^9 3^3,\quad -2^{12}3^3,\quad -2^{12}3^5.
\]
Write $\chi_q$ for the quadratic character of $\F_q$, extended by
$\chi_q(0)=0$. Define
\begin{equation}\label{trace}
 \mathcal T_q(x,y)=-\sum_{u\in\F_q}\chi_q(u^3+3yu-2x).
\end{equation}
If $q\nmid z$ this sum equals $a_q(F_{x,y})$. For the general
Weierstrass model the corresponding expression is
\begin{equation}\label{reftrace}
 a_q(E)=-\sum_{u\in\F_q}
 \chi_q\bigl((a_1u+a_3)^2+4(u^3+a_2u^2+a_4u+a_6)\bigr).
\end{equation}
Indeed, for fixed $u$ the equation in $v$ has $1+\chi_q(\Delta_u)$
solutions, where $\Delta_u$ is its discriminant. Summing over $u$ and
adding the point at infinity gives both formulas.

\begin{lem}\label{tt}
For the same $E,d$ as in Proposition~\ref{six} and every prime
$q\nmid186$, one has
\begin{align}
 q\nmid W&\quad\Longrightarrow\quad
 \mathcal T_q(x,y)\equiv\chi_q(d)a_q(E)\pmod{31}, \label{good}\\
 q\mid W&\quad\Longrightarrow\quad
 a_q(E)^2\equiv(q+1)^2\pmod{31}. \label{bad}
\end{align}
\end{lem}
\begin{proof}
At a prime of good reduction, arithmetic Frobenius acts on
$31$-torsion with trace congruent to the point-count trace modulo
$31$. Indeed reduction identifies the prime-to-$q$ torsion with
that of the reduction, and Frobenius on the $31$-adic Tate module
has characteristic polynomial $T^2-a_q(E)T+q$ for a curve $E$
\cite[V.2.3.1, VII.3.1 and VII.7.1]{AEC}.
The equivalence $q\mid W\Longleftrightarrow q\mid z$ allows us
to separate the two reduction types.

Suppose first that $q\nmid W$. Both $F_{x,y}$ and its twist have
good reduction since $d$ and $\Delta$ are $q$-adic units. In the
trace sum for the twist, substituting $u=d u'$ factors $d^3$ out
of the cubic. The resulting trace is $\chi_q(d)\mathcal T_q(x,y)$.
Proposition~\ref{six} identifies this trace modulo $31$ with
$a_q(E)$. Multiplying by $\chi_q(d)$ proves \eqref{good}.

Now suppose $q\mid W$. Primitivity gives $q\nmid y$, so the
twisted model has $v_q(d^4c_4)=0$ and $v_q(d^6\Delta)>0$. It is
minimal since a decrease of the discriminant valuation would
require divisibility of $d^4c_4$ by $q^4$. The reduction is
multiplicative by \cite[Proposition VII.5.1]{AEC}.
In the split case Tate uniformisation
\cite[Theorem V.5.3]{Silverman} identifies the geometric points
with $\overline{\Q_q}^\times/\xi^{\Z}$ for a parameter
$\xi\in\Q_q^\times$ of positive valuation. A class killed by $31$
has a representative $h$ with $h^{31}=\xi^k$. Sending it to
$k\bmod31$ gives the Galois-equivariant exact sequence
\[
 0\longrightarrow\mu_{31}\longrightarrow F_{x,y}^{(d)}[31]
 \longrightarrow\Z/31\Z\longrightarrow0.
\]
Here $\mu_{31}$ is the group of $31$st roots of unity.
Changing $h$ by a power of $\xi$ changes $k$ by a multiple of $31$.
If $31\mid k$, dividing $h$ by $\xi^{k/31}$ gives a root of unity
in the same class. Conversely no nontrivial power of $\xi$ is a
root of unity because its valuation is nonzero. This proves exactness
at the first two terms, and a $31$st
root of $\xi$ maps to $1$. An arithmetic Frobenius lift acts on
the two successive factors by $q$ and $1$. In the nonsplit case
the two tangents at the node are exchanged by Frobenius. The
unramified quadratic twist gives split reduction and changes both
eigenvalues by a common sign. In either case the trace is
$\pm(q+1)$ modulo $31$. Applying Proposition~\ref{six} and
squaring proves \eqref{bad}.
\end{proof}

The parameter changes used below preserve the test. For
$c\in\F_q^\times$ the substitutions $u=c^2u'$ and $u=-u'$ in
\eqref{trace} give, respectively,
\begin{equation}\label{tracescale}
 \mathcal T_q(c^6x,c^4y)=\mathcal T_q(x,y),\qquad
 \mathcal T_q(-x,y)=\chi_q(-1)\mathcal T_q(x,y).
\end{equation}
Thus a squared trace test ignores both the sign of $x$ and the
twist. In the unsquared tests we keep the global choice made in
Proposition~\ref{six}.

\section{The quartic parametrisations}\label{quartic}
We now use $x^2=(-y)^3+W^3$. There are three parametrisations
and two choices of the base equal to $W$ in each. We first reduce
these six choices to three. In each surviving case a single
quadratic norm will account for the entire $31$st power.

\subsection{All orientations}
The triple $(x,-y,W)$ is primitive because $W=w^{31}$. By
Siksek and Stoll \cite[Theorem~2.1]{SS}, following
\cite[Theorem~14.3.1]{Cohen}, there are coprime integers $s,t$
such that $\{-y,W\}=\{U_j,V_j\}$ and $x=\pm X_j$ for one of
the following families. The historical references given in
\cite[\S 2]{SS} are Mordell \cite[p.~235]{Mordell} and
Edwards \cite[Appendix B.1]{Edwards}.

\smallskip\noindent\textbf{Family $(\pone)$.}
Here $s$ is odd and $3\nmid s-t$. We expand the product of degrees
two and four for $X_1$ and leave both bases factored,
\begin{align*}
 X_1&=s^6-20s^3t^3-8t^6,\\
 U_1&=s(s+2t)(s^2-2st+4t^2),\\
 V_1&=-4t(s-t)(s^2+st+t^2).
\end{align*}
\noindent\textbf{Family $(\ptwo)$.}
Here $s,t$ have opposite parity and $3\nmid s-t$. Put
$K=s^4+2s^3t+2st^3+t^4$. The three forms are
\begin{align*}
 X_2&=3(s^2-t^2)(K+6s^2t^2),\\
 U_2&=s^4-4s^3t-6s^2t^2-4st^3+t^4,\qquad V_2=2K.
\end{align*}
\noindent\textbf{Family $(\pthree)$.}
Here $s,t$ have opposite parity and $3\nmid t$. The forms are
\begin{align*}
 X_3&=6st(3s^4+t^4),\\
 U_3&=t^4+6s^2t^2-3s^4,\qquad V_3=3s^4+6s^2t^2-t^4.
\end{align*}

Each identity $X_j^2=U_j^3+V_j^3$ can be checked by expansion.
Equivalently, the difference is homogeneous of degree twelve,
so its values at $(s,1)$ for $s=0,\ldots,12$ determine all its
coefficients. The program in \sref{code} checks that these values
vanish. Exhaustiveness, including the interchange of the two
summands, is the assertion used from \cite[Theorem~2.1]{SS}.

Coprimality means that $s,t$ never both reduce to zero modulo a
prime. Multiplying them by a common nonzero scalar modulo $q$ scales
$x$ by its sixth power and both bases by its fourth power.
Consequently \eqref{tracescale} and the condition $q\mid W$
depend only on $[s:t]\in\PP^1(\F_q)$. For all the projective
enumerations we use the order
\begin{equation}\label{proj}
 (s,1)\quad(0\le s<q),\qquad (1,0).
\end{equation}
This includes the possibility that $q$ divides one parameter.

\subsection{The first family}
The two linear factors of each base in $(\pone)$ let us normalise
the power condition without guessing a $31$st root. The remaining
projective pairs can then be tested at the very same prime.

\begin{prop}\label{first}
Neither choice of $W$ in $(\pone)$ is possible.
\end{prop}
\begin{proof}
If $W=U_1$, a prime shared by $s$ and either other factor divides
$2t$, contradicting $\gcd(s,t)=1$ and the oddness of $s$.
Modulo $s+2t$ the quadratic factor is $12t^2$. Since $s+2t$ is
coprime to $t$, is odd and is congruent to $s-t$ modulo $3$, the
three factors are pairwise coprime.

If $W=V_1$, the quadratic $s^2+st+t^2$ is odd, is coprime to $t$,
and reduces to $3t^2$ modulo $s-t$. It is therefore coprime to
$s-t$ as well. Since $\gcd(t,s-t)=1$ and exactly one of $t,s-t$
is even, we attach $-4$ to that even factor. The resulting
triples of factors are listed below. Each triple consists of
pairwise coprime nonzero integers with product $w^{31}$. Every
prime exponent in each factor is a multiple of $31$, and a minus
sign can be absorbed into the odd power. Thus each factor is
itself a $31$st power.

Take $q=373$. The $31$st powers in $\F_q$ form the set
\[
 \mathcal D=\{0\}\cup\{h:h^{12}=1\}
 =\{0,\pm1,\pm69,\pm88,\pm89,\pm104,\pm173\}.
\]
Indeed $q-1=12\cdot31$, and the twelve distinct nonzero entries
have twelfth power one. Denote the factors in order by $\ell_1,\ell_2,Q_0$,
with the first two linear and $Q_0$ quadratic. The change from
$(s,t)$ to $(\ell_1,\ell_2)$ is invertible modulo $q$ in all three rows.
If $\ell_1\ne0$ modulo $q$, the ratios $\ell_2/\ell_1,Q_0/\ell_1^2$ must lie
in $\mathcal D$. If $\ell_1=0$ modulo $q$, we require $Q_0/\ell_2^2$
in $\mathcal D$. These ratios are unchanged by projective scaling.
The surviving pairs are
\[
\begin{array}{@{}cll@{}}
\toprule W&(\ell_1,\ell_2,Q_0)&[s:t]\text{ passing the test}\\
\midrule
U_1&(s,s+2t,s^2-2st+4t^2)&[0:1],\ [1:0]\\
V_1&(-4t,s-t,s^2+st+t^2)&[1:0]\\
V_1&(t,-4(s-t),s^2+st+t^2)&\varnothing\\
\bottomrule
\end{array}
\]
For a short verification set $(\ell_1,\ell_2)=(1,h)$ with $h\in\mathcal D$.
Solving the two linear equations and substituting into $Q_0$ gives
in row order
\[
 h^2-3h+3,\qquad h^2-\tfrac34h+\tfrac3{16},\qquad
 \tfrac1{16}h^2-\tfrac34h+3.
\]
Testing the thirteen listed values of $h$ for membership of these
expressions in $\mathcal D$ leaves only $h=1$ in the first row.
For $(\ell_1,\ell_2)=(0,1)$ the values of $Q_0$ are $1,1,1/16$,
of which the first two belong to $\mathcal D$.

In the order of Proposition~\ref{six} the reference traces
from \eqref{reftrace} and their squares satisfy
\[
 (a_{373}(E))_E=(32,-34,14,-4,23,11),\qquad
 (a_{373}(E)^2)_E\equiv(1,9,10,16,2,28)\pmod{31}.
\]
The pair $[1:0]$ in the first row
gives $y=0$ modulo $373$ and $\mathcal T_{373}=13$ for either sign of $x$.
Its square is $14$ modulo $31$. The other two surviving pairs
have $W=0$ modulo $373$, so \eqref{bad} would require the square
$(373+1)^2\equiv4\bmod31$. Neither $14$ nor $4$ occurs in the
list of reference squares.
\end{proof}

\subsection{The three remaining rows}
In $(\ptwo)$ opposite parity makes $K$ odd. Thus $v_2(V_2)=1$,
whereas $v_2(W)=31v_2(w)$, and only $W=U_2$ remains. Both bases
in $(\pthree)$ are odd. From now on $(\ptwo)$ and $(\pthree)$
designate the choices $W=U_2$ and $W=U_3$, respectively, and
$(\qthree)$ designates $W=V_3$. We introduce two quadratic forms
$A,B$ and a sign $\eta$ in each row,
\begin{equation}\label{rows}
\begin{array}{@{}ccccccr@{}}
\toprule
\text{row}&x&y&W&A&B&\eta\\
\midrule
\ptwo&X_2&-V_2&U_2&(s-t)^2&2st&1\\
\pthree&X_3&-V_3&U_3&t^2+3s^2&2s^2&1\\
\qthree&X_3&-U_3&V_3&t^2-3s^2&2s^2&-1\\
\bottomrule
\end{array}
\end{equation}
The sign of $x$ in this display is compatible with the choice in
Proposition~\ref{six}. Interchanging $s,t$ in $(\ptwo)$ or replacing
$s$ by $-s$ in either of the other rows reverses $x$ while preserving
all parameter restrictions and every other column.

The three norm expressions are $(s-t)^4-12s^2t^2$ and
$(t^2\pm3s^2)^2-12s^4$. Expanding gives $U_2,U_3,-V_3$ in
row order. In all cases $A$ is odd, $B$ is even, and the restriction
at $3$ gives $3\nmid A$. Therefore
\begin{equation}\label{norm}
 A^2-3B^2=\eta W,\qquad W\equiv\eta\bmod3,\qquad \gcd(W,6)=1.
\end{equation}
We also have $\gcd(A,B)=1$. For $(\ptwo)$ use
$\gcd(s-t,st)=1$. In the other rows an odd prime dividing $B$
would divide $s$ and hence could not divide $t^2\pm3s^2$.
Since $z\equiv w\equiv W\bmod3$, the label $\cl{96a1}$ is
excluded. Two more labels can be removed before the norm descent.

\begin{lem}\label{small}
In $(\ptwo)$ and $(\pthree)$ the remaining labels are contained in
$\{\cl{864b1},\cl{288a1}\}$. In $(\qthree)$ they are contained in
$\{\cl{864a1},\cl{288a1}\}$.
\end{lem}
\begin{proof}
The last column of Proposition~\ref{six} leaves only
$\cl{864c1}$ to exclude for the first two rows and $\cl{54a1}$
for the last. The tests below use the parameter order \eqref{proj}.
Substitution into the respective quartics gives $W\ne0$ modulo $q$
for every pair, and \eqref{trace} and \eqref{reftrace} give
\[
\begin{array}{@{}cccrl@{}}
\toprule E&\text{row}&q&a_q(E)&\mathcal T_q\\
\midrule
\cl{864c1}&\ptwo&7&1&-3,0,3,0,-3,0,0,3\\
\cl{864c1}&\pthree&7&1&0,3,0,3,-3,0,-3,0\\
\cl{54a1}&\qthree&5&3&4,1,-2,-2,1,-2\\
\bottomrule
\end{array}
\]
At $7$ the trace squares are in $\{0,9\}$ and must equal $1$
modulo $31$. At $5$ they are in $\{1,4,16\}$ and must equal $9$
modulo $31$. These contradictions to \eqref{good} prove both
assertions independently of the twist.
\end{proof}

\section{Determining the unit exponent}\label{sieve}
Equation~\eqref{norm} gives a product of conjugate factors. Taking a
$31$st root of each factor leaves an ambiguity from the units.
We first show that one residue class modulo $31$ measures this
ambiguity, then extract it locally from the very parameters used to
compute the Frobenius trace.

\subsection{A factorisation in a real quadratic field}
Put $K_0=\Q(\sqrt3)$, write a bar for its nontrivial automorphism,
and work in the ring $\mathcal R=\Z[\sqrt3]$. Write
$N_0(\alpha)=\alpha\bar\alpha$ and $\ee=2+\sqrt3$.
The factors of interest are $\alpha=A+B\sqrt3$ and
$\bar\alpha=A-B\sqrt3$.

\begin{lem}\label{unit}
For the data in \eqref{rows} there are coprime integers $a,b$ of
opposite parity, with $3\nmid a$, and a unique residue class $i$
modulo $31$ such that
\begin{equation}\label{unitid}
 A+B\sqrt3=\ee^i(a+b\sqrt3)^{31},\qquad a^2-3b^2=\eta w.
\end{equation}
Any integer representative of $i$ may be used after changing $a,b$.
\end{lem}
\begin{proof}
We first justify unique factorisation and the description of units
needed here. For $\gamma=r_0+r_1\sqrt3\in K_0$, choose integers
$n_0,n_1$ with $|r_j-n_j|\le1/2$. Then
\[
 \left|N_0\bigl(\gamma-(n_0+n_1\sqrt3)\bigr)\right|
 =\left|(r_0-n_0)^2-3(r_1-n_1)^2\right|\le3/4.
\]
Applying this to a quotient of two elements of $\mathcal R$ gives
division with strictly smaller absolute norm of the remainder.
Hence $\mathcal R$ is Euclidean and has unique factorisation.

A unit has norm $\pm1$, and norm $-1$ is impossible modulo $3$.
If a unit $h=h_0+h_1\sqrt3$ is greater than one in the chosen real
embedding, its conjugate is $1/h$ and lies between zero and one.
It follows that $h_0,h_1$ are positive integers. The equation
$h_0^2=1+3h_1^2$ shows that $h\ge2+\sqrt3=\ee$, with equality
when $h_1=1$. Every positive unit can be scaled by a power of $\ee$
into $[1,\ee)$, where the only unit is $1$. Consequently
$\mathcal R^\times=\{\pm\ee^j:j\in\Z\}$.

Suppose a prime element divides both $\alpha$ and $\bar\alpha$.
It then divides $2A$ and $2B\sqrt3$. Since
$\alpha\bar\alpha=(\eta w)^{31}$ and $\gcd(w,6)=1$, it cannot
divide $2$ or $\sqrt3$. It would therefore divide both $A$ and
$B$, contrary to an integral B\'ezout identity for these integers.
Thus the two factors are coprime. Each exponent in the factorisation
of $\alpha$ is a multiple of $31$, so
$\alpha=\pm\ee^j\beta^{31}$ with $\beta\in\mathcal R$.
Absorb the sign into $\beta$ and, writing $j=i+31k$, replace
$\beta$ by $\ee^k\beta$. This proves the first identity in
\eqref{unitid}. In any two such expressions the two bases are
associates by unique factorisation. Their ratio is a unit and its
$31$st power equals $\ee$ to the difference of the exponents.
The unit description proves uniqueness of the class of $i$.

Write the new base as $a+b\sqrt3$. Taking norms and using the
injectivity of the odd power on $\Z$ gives the second identity in
\eqref{unitid}. If a rational prime divided $a,b$, the first
identity would place $\alpha$ in that prime times $\mathcal R$,
forcing it to divide $A,B$. Finally $\eta w$ is odd and prime to
$3$. Reducing the norm first modulo $2$ and then modulo $3$ gives
opposite parity and $3\nmid a$.
\end{proof}

\subsection{A test that works at split and inert primes}
A common rescaling of $s,t$ multiplies $\alpha$ and $\bar\alpha$
by the same square. Passing to their quotient removes this square
and places the computation in a cyclic group. For $q\nmid186$
write $\mathcal R_q=\F_q[u]/(u^2-3)$, with $u$ also denoting the residue
class of the indeterminate. Conjugation sends $u$ to $-u$. Put
\[
 G_q=\{h\in \mathcal R_q^\times:h\bar h=1\}.
\]
If $\chi_q(3)=1$, evaluating at the two square roots of $3$ identifies
$\mathcal R_q$ with $\F_q\times\F_q$, and $G_q$ consists of pairs
$(h,h^{-1})$ with $h\in\F_q^\times$. If $\chi_q(3)=-1$,
$\mathcal R_q=\F_{q^2}$ and conjugation is $h\mapsto h^q$. The kernel of
$h\mapsto h^{q+1}$ in the cyclic group of order $q^2-1$ has order
$q+1$. In either case $G_q$ is cyclic of order $q-\chi_q(3)$.

Assume that $31\mid q-\chi_q(3)$ and $q\nmid W$. Define
\begin{equation}\label{torus}
 m_q=\frac{q-\chi_q(3)}{31},\qquad
 g_q=(2+u)^{2m_q},\qquad c_q=\frac{(A+uB)^2}{A^2-3B^2}.
\end{equation}
The norms of $A+uB$ and $a+ub$ are nonzero by \eqref{norm} and
\eqref{unitid}, so both elements are invertible, even in the split
case. Dividing the first identity of \eqref{unitid} by its conjugate
gives in $G_q$
\[
 c_q=\frac{A+uB}{A-uB}
     =(2+u)^{2i}\left(\frac{a+ub}{a-ub}\right)^{31}.
\]
The quotient in parentheses has order dividing $31m_q$, and hence
\begin{equation}\label{unitlog}
 c_q^{m_q}=g_q^i.
\end{equation}
The left side depends only on the projective pair $[s:t]$. For
example, in row $(\ptwo)$ the pair $(1,0)$ gives $A=1$, $B=0$
and $c_q=1$. If $g_q$ has order $31$, this pair contributes only
index zero. This is the local class of the solution with $x=3$,
$y=-2$ and $w=1$, and it cannot be removed by further necessary tests.

The table lists $g_q$ in the basis $1,u$. The product
of $(r_0,r_1)$ and $(s_0,s_1)$ is
$(r_0s_0+3r_1s_1,r_0s_1+r_1s_0)$ with coefficients reduced modulo $q$.
\[
\begin{array}{@{}crrr@{\qquad}crrr@{}}
\toprule
q&\chi_q(3)&m_q&g_q&q&\chi_q(3)&m_q&g_q\\
\midrule
311&1&10&(174,305)&929&-1&30&(572,489)\\
373&1&12&(239,197)&1427&1&46&(772,312)\\
557&-1&18&(453,166)&1489&1&48&(1414,912)\\
683&1&22&(441,218)&&&&\\
\bottomrule
\end{array}
\]
Since $2+u$ has norm one, $g_q^{31}=1$. Its second coordinate
is nonzero in every row, so its order is exactly $31$. Every
$c_q^{m_q}$ belongs to the unique subgroup of order $31$, since
its $31$st power is one. Thus the lookup in \eqref{unitlog} gives
exactly one index for every pair with $W\ne0$ in $\F_q$.

\subsection{Computing the intersections}
The sieve keeps the curve, the row of \eqref{rows}, and, when
needed, the twist fixed. The projective parameter may vary from
prime to prime. An actual solution, however, must give the same
unit index at every prime.

\begin{prop}\label{indices}
With the labels in Lemma~\ref{small}, the possible values of $i$
in \eqref{unitid} are contained in the following sets. A dash
denotes a comparison already excluded by Lemma~\ref{small}.
\[
\begin{array}{@{}lccc@{}}
\toprule
 E&\ptwo&\pthree&\qthree\\
\midrule
 \cl{864b1}&\{0\}&\{1\}&\text{---}\\
 \cl{864a1}&\text{---}&\text{---}&\{0,15\}\\
 \cl{288a1}&\{-1\}&\{0\}&\{0\}\\
\bottomrule
\end{array}
\]
\end{prop}
\begin{proof}
For each comparison initialise $I=\Z/31\Z$. For every prime in its
table below, the displayed reference trace satisfies
$a_q(E)^2\not\equiv(q+1)^2\bmod31$. By \eqref{bad} any solution
must have $q\nmid W$. The following finite calculation therefore
suffices.
\begin{enumerate}
\item Tabulate $g_q^j\mapsto j$ for $0\le j<31$. Initialise a set
$S_q=\varnothing$ and a counter $N_q=0$.
\item For each of the $q+1$ pairs in \eqref{proj}, evaluate
\eqref{rows} modulo $q$. Discard a pair if $W=0$ in $\F_q$, or
if the trace from \eqref{trace} fails the comparison specified below.
\item For every other pair increase $N_q$ by one. Compute $c_q$ by
\eqref{torus} and insert the index of $c_q^{m_q}$ into $S_q$.
\item Replace $I$ by $I\cap S_q$.
\end{enumerate}
Thus $N_q$ counts pairs before repeated indices are removed.
By \eqref{tracescale} and \eqref{unitlog}, the reduction of any
solution contributes its actual $i$ to $S_q$. Induction over the
primes shows that $I$ always contains that index. The calculation
uses the two character sums \eqref{trace} and \eqref{reftrace} and
arithmetic of pairs as above. The full local sets and intersections
are recorded by \code{verify_traces.py}.

There are two comparisons using squared traces and four choices of
twist for each of four further curve--row pairs. Each comparison
uses five primes. Summing $q+1$ over the two lists of primes below
gives $4288$ and $2858$, respectively. Thus there are
$2\cdot4288+16\cdot2858=54\,304$ projective pairs counted with
multiplicity before discarding any pair. A trace computed for one
row and prime can be reused for all four twists.

\smallskip\noindent\textbf{The label $\cl{864b1}$.}
For this label use the necessary condition $\mathcal T_q^2\equiv a_q(E)^2$
modulo $31$. Set $S_0=\{0,1,2,3,6,7,10,12,14,15,16,17,18,26,27\}$
and let $S_0+1$ denote its translate modulo $31$. The last two columns
give $I$ after each prime, and $N_q$ is common to both rows.
\[
\begin{array}{@{}rrrll@{}}
\toprule
q&a_q(E)&N_q&I(\ptwo)&I(\pthree)\\
\midrule
311&-18&40& S_0&S_0+1\\
373&23&36&\{0,1,2,6,12,17,18\}&\{1,2,3,7,13,18,19\}\\
683&24&72&\{0,2,12,17,18\}&\{1,3,13,18,19\}\\
1427&-18&62&\{0,2\}&\{1,3\}\\
1489&-51&104&\{0\}&\{1\}\\
\bottomrule
\end{array}
\]

The relation between the columns can also be proved directly.
Starting from $(\ptwo)$ at $(s,t)$, let primes on the symbols in
\eqref{rows} denote their values in $(\pthree)$ at $(s+t,s-t)$.
Expansion gives
\[
 x'=8x,\qquad y'=4y,\qquad W'=4W,\qquad
 A'=4A+6B,\qquad B'=2A+4B.
\]
The change of parameters has determinant $-2$, so it permutes
$\PP^1(\F_q)$. The first two identities twist the Frey curve by
$2$, preserving the squared trace. The last two give
$A'+uB'=2(2+u)(A+uB)$, so $c'_q=(2+u)^2c_q$.
Equation~\eqref{unitlog} therefore shifts the index by one.
This proves equality of the counts and the translation of the
intersections. As a check on the surviving class, $(1,0)$ in
$(\ptwo)$ gives $c_q=1$ and $(x,y)=(3,-2)$, for which
$F_{3,-2}^{(-2)}$ is precisely the model $\cl{864b1}$.

\smallskip\noindent\textbf{The labels $\cl{864a1}$ and $\cl{288a1}$.}
For each $d\in\{1,2,3,6\}$ use $\mathcal T_q\equiv\chi_q(d)a_q(E)\bmod31$.
The traces and character values needed at these primes are
\[
\begin{array}{@{}lrrrrr@{}}
\toprule q &311&373&557&683&929\\
\midrule
a_q(\cl{864a1})&18&-4&-41&-12&-20\\
a_q(\cl{288a1})&0&14&28&0&40\\
\chi_q(2)&1&-1&-1&-1&1\\
\chi_q(3)&1&1&-1&1&-1\\
\bottomrule
\end{array}
\]
We compute intersections separately for the four twists. In the
next table the five numerical columns give the successive values
of $|I|$. We group twists only when these cardinalities and the
final sets agree.
\begin{equation}\label{signed}
\begin{array}{@{}lccrrrrrc@{}}
\toprule
E&\text{row}&d&311&373&557&683&929&I_{\rm final}\\
\midrule
\cl{864a1}&\qthree&1,3&15&0&0&0&0&\varnothing\\
&\qthree&2&15&12&2&2&1&\{15\}\\
&\qthree&6&15&12&5&4&1&\{0\}\\
\midrule
\cl{288a1}&\ptwo&1,3&16&0&0&0&0&\varnothing\\
&\ptwo&2&16&12&4&1&1&\{-1\}\\
&\ptwo&6&16&12&5&0&0&\varnothing\\
&\pthree&1&16&12&4&1&1&\{0\}\\
&\pthree&2,6&16&0&0&0&0&\varnothing\\
&\pthree&3&16&12&5&0&0&\varnothing\\
&\qthree&1,3&16&0&0&0&0&\varnothing\\
&\qthree&2&16&12&5&2&1&\{0\}\\
&\qthree&6&16&12&3&0&0&\varnothing\\
\bottomrule
\end{array}
\end{equation}

Consider the second row, with curve $\cl{864a1}$, parameters
$(\qthree)$ and $d=2$. After the first two primes the intersection is
\[
 I=\{0,1,2,3,6,7,10,14,15,16,26,27\}.
\]
At $557$ the trace target is $41$ modulo $31$.
The six surviving pairs have $t=1$
and $s=\pm1,\pm154,\pm159$. The three pairs of signs give indices
$15,7,28$, respectively. Indeed for $s=t=1$ we have
$(x,y,W,A,B)=(24,-4,8,-2,2)$ and $c_{557}=-2+u$. Then
$c_{557}^{18}=529+182u=g_{557}^{15}$. The other two powers in the
same order are $277+304u$ and $302+300u$. Intersecting
$\{7,15,28\}$ with the preceding set leaves $\{7,15\}$. The prime
$683$ retains both, and $929$ retains only $15$. Taking the union of
the final sets over $d$ for each label and row proves the proposition.
\end{proof}

\section{From unit exponents to two square conditions}\label{binom}
The indices $0,1,-1$ in Proposition~\ref{indices} allow us to
read a square or twice a square from one coefficient of
$\ee^{-i}(A+B\sqrt3)$. The remaining index $15$ will require a
different multiplier. For both arguments we separate the even
and odd terms of the binomial expansion. We distinguish the indexed
quartics $U_j,V_j$ of \sref{quartic} from the degree-thirty forms
\begin{align}
 U(a,b)&=\sum_{j=0}^{15}\binom{31}{2j}3^j a^{30-2j}b^{2j},\label{U}\\
 V(a,b)&=\sum_{j=0}^{15}\binom{31}{2j+1}3^j a^{30-2j}b^{2j}.\label{V}
\end{align}
In particular
\[
 (a+b\sqrt3)^{31}=aU(a,b)+bV(a,b)\sqrt3.
\]
Every summand has even exponents and positive coefficient, and
the two end terms cannot both vanish for a nonzero real pair.
Thus both forms are positive. When $a,b$ have opposite parity,
only the first term survives modulo two if $a$ is odd, and only
the last term if $b$ is odd. These four end coefficients are
$1,31\cdot3^{15},31,3^{15}$, all odd.

\subsection{Excluding the index 15}
The identity $2\cdot15+1=31$ suggests absorbing the unit by
multiplying by an element whose square is a rational multiple of
$\ee$. The resulting coefficient has a positive divisor whose
prime factors can be controlled modulo $3$.

\begin{lem}\label{exception}
The case $(\qthree)$ with $i=15$ is impossible.
\end{lem}
\begin{proof}
Choose the representative $15$ in Lemma~\ref{unit}. Put $C_0=a+b$,
$D=a+3b$. We have
\[
 (3+\sqrt3)^2=6\ee,\qquad
 (3+\sqrt3)(a+b\sqrt3)=3C_0+D\sqrt3.
\]
Consequently $(3+\sqrt3)\ee^{15}=(3+\sqrt3)^{31}/6^{15}$.
On the left of \eqref{unitid} the product with $3+\sqrt3$ has
coefficients $3(A+B)$ and $A+3B$. In $(\qthree)$ this gives
\begin{equation}\label{exceptionid}
 3(t^2-s^2)+(t^2+3s^2)\sqrt3
       =\frac{(3C_0+D\sqrt3)^{31}}{6^{15}} .
\end{equation}
The coefficient of $\sqrt3$ on the right, multiplied by $2^{15}$, is
\[
 \sum_{j=0}^{15}\binom{31}{2j+1}3^{15-j}C_0^{30-2j}D^{2j+1}
        =D\,U(D,C_0).
\]
The last equality uses $k=15-j$ and
$\binom{31}{2j+1}=\binom{31}{2k}$. Thus
\begin{equation}\label{exceptionco}
                2^{15}(t^2+3s^2)=D\,U(D,C_0).
\end{equation}
Since $3\nmid t$, the left side is positive. The equation excludes
$(D,C_0)=(0,0)$, so positivity of $U(D,C_0)$ gives $D>0$.
Opposite parity makes $D$ odd and $3\nmid D$ since $3\nmid a$.
Modulo $3$, only the $j=0$ term of $U(D,C_0)$ survives. Thus
\[
 D\equiv D^{31}\equiv 2^{15}t^2\equiv-1\pmod3.
\]
On the other hand every prime $\ell\mid D$ is at least five and
divides $t^2+3s^2$. If $\ell\mid s$ it would divide $t$, contrary
to coprimality. Hence $(t/s)^2=-3$ in $\F_\ell$ and
$(-1+t/s)/2$ is a root of $T^2+T+1$. This root has order three
since $\ell\ne3$, so $3\mid\ell-1$. Multiplying these prime powers
gives $D\equiv1\bmod3$ even if $D=1$, a contradiction.
\end{proof}

\subsection{Reading the remaining coefficients}
Choose the representatives $i=0,1,-1$ as applicable, with $a,b$
always taken for that representative in Lemma~\ref{unit}. To
identify the required coefficient, use
\[
 \ee^{\pm1}(A+B\sqrt3)=(2A\pm3B)+(2B\pm A)\sqrt3.
\]
For $\cl{864b1}$ and $(\ptwo)$ the rational coefficient at $i=0$
is $A=(s-t)^2$. For $(\pthree)$ at $i=1$ it becomes
$2A-3B=2t^2$ after multiplication by $\ee^{-1}$. For $(\ptwo)$
at $i=-1$ the coefficient of $\sqrt3$ after multiplication by $\ee$
is $A+2B=(s+t)^2$. In the two rows with subscript $3$ at $i=0$
that coefficient is $B=2s^2$. Suppressing the arguments of $U,V$,
Proposition~\ref{indices} and Lemma~\ref{exception} now give
\begin{equation}\label{coeftable}
\begin{array}{@{}lcccl@{}}
\toprule
E&\text{row}&i&\text{coefficient}&\text{value}\\
\midrule
\cl{864b1}&\ptwo&0&aU&(s-t)^2\\
\cl{864b1}&\pthree&1&aU&2t^2\\
\cl{288a1}&\ptwo&-1&bV&(s+t)^2\\
\cl{288a1}&\pthree&0&bV&2s^2\\
\cl{288a1},\,\cl{864a1}&\qthree&0&bV&2s^2\\
\bottomrule
\end{array}
\end{equation}
Every entry in the last column is nonzero. In $(\ptwo)$ this follows
from opposite parity. In $(\pthree)$ and $(\qthree)$ the factor
$st$ of $X_3$ cannot vanish since $x\ne0$. We next separate the
linear factor $a$ or $b$ from the degree-thirty form. The only odd
prime that may divide both factors is $31$.

\begin{prop}\label{sq}
Let $h\in\{1,2\}$ and $v\in\Z\setminus\{0\}$. For $a,b$ as in
Lemma~\ref{unit}, the following implications hold.
\begin{enumerate}
\item $aU(a,b)=hv^2$ implies $a>0$, $31\nmid a$ and $U(a,b)=e^2$.
\item $bV(a,b)=hv^2$ implies $b>0$, $31\mid b$ and $V(a,b)=31e^2$.
\end{enumerate}
In each assertion $e$ is a positive odd integer.
\end{prop}
\begin{proof}
For the first assertion $U>0$ forces $a>0$. Reduction modulo $a$
gives $U\equiv31\cdot3^{15}b^{30}\bmod a$. Since $3\nmid a$
and $\gcd(a,b)=1$, it follows that $\gcd(a,U)\mid31$. At every
odd prime $\ell\ne31$ dividing $U$ we obtain
$v_\ell(U)=v_\ell(hv^2)=2v_\ell(v)$. We have seen that $U$ is odd.

If $31\mid a$, then $31\nmid b$ and every term of \eqref{U}
except the last contains $a^2$. Hence
\[
 U\equiv31\cdot3^{15}b^{30}\pmod{31^2},\qquad
 U/31\equiv3^{15}b^{30}\equiv-1\pmod{31}.
\]
Here $3^{15}\equiv-1$ by repeated squaring and $b^{30}\equiv1$
by Fermat's theorem. In particular $v_{31}(U)=1$. All valuations
of the positive integer $U/31$ are then even, so it is a square.
This contradicts the nonsquareness of $-1$ modulo $31$, since an
element of order four cannot exist in a group of order thirty.
Therefore $31\nmid a$, and $v_{31}(U)=2v_{31}(v)$ as well.
This proves $U=e^2$ for a positive odd $e$.

For the second assertion $V>0$ gives $b>0$, and
$V\equiv31a^{30}\bmod b$ shows that $\gcd(b,V)\mid31$. Again
$V$ is odd and $v_\ell(V)$ is even for every odd $\ell\ne31$.
If $31\nmid b$, the same holds at $31$ and $V$ is a square.
But in \eqref{V} the binomial coefficients except the last are
divisible by $31$, giving $V\equiv3^{15}b^{30}\equiv-1\bmod31$.
This is impossible. Thus $31\mid b$ and $31\nmid a$.
All terms after $31a^{30}$ contain $b^2$, so
$V\equiv31a^{30}\bmod31^2$. We obtain $v_{31}(V)=1$ and
$V=31e^2$ for a positive odd $e$.
\end{proof}

\subsection{The rational points forced by the equation}
Only even powers of $a,b$ occur in \eqref{U} and \eqref{V}.
Dividing by $b^{30}$ therefore reduces the degree from thirty to
fifteen in the variable $(a/b)^2$. The following affine change of
that variable fixes the same denominator for both curves.

\begin{cor}\label{forcedpoint}
Suppose $b\ne0$ in a row of \eqref{coeftable}. With $e$ as in
Proposition~\ref{sq}, put
\begin{equation}\label{point}
 X=\frac{a^2-3b^2}{4b^2},\qquad Y=\frac{e}{2^{15}b^{15}}.
\end{equation}
The pair $(X,Y)$ lies on $C_+(\Q)$ for either of the first two
rows and on $C_-(\Q)$ for the last three. In all cases
\begin{equation}\label{neg}
 v_2(X)=-2-2v_2(b)<0.
\end{equation}
\end{cor}
\begin{proof}
Since $3+4X=a^2/b^2$, multiplying its $(15-j)$th power by
$b^{30}$ gives $a^{30-2j}b^{2j}$. Thus \eqref{fplus} and
\eqref{fminus} give
\[
 4^{15}b^{30}f_+(X)=U(a,b),\qquad
 31\cdot4^{15}b^{30}f_-(X)=V(a,b).
\]
In the first case use $U=e^2$ and in the second $V=31e^2$.
Both give the required square $Y^2=e^2/(4^{15}b^{30})$.
Finally $a,b$ have opposite parity, so the numerator of $X$
is odd. Its denominator has valuation $2+2v_2(b)$, proving
\eqref{neg}.
\end{proof}

The case $b=0$ is left in the original parameters and will be
settled in \sref{finish}. For $b\ne0$ it now suffices to exclude
rational points satisfying \eqref{neg}. The next section identifies
a common field in which the two descents can be performed.

\section{The common real cyclotomic field}\label{field}
The two square conditions of \sref{binom} lead to different real
orderings of the roots. We compute those orderings in one field so
that we can treat both curves using the same units. We also need to
know exactly where two roots can coincide after reduction.

\subsection{Roots and discriminants}
Fix $\zeta=\exp(2\pi\mathrm i/31)$ and put $r=\zeta+\zeta^{-1}$ and
$M=\Q(r)$. The polynomial
$\Phi_{31}(Z)=1+Z+\cdots+Z^{30}$ is irreducible since
$\Phi_{31}(1+Z)$ is Eisenstein at $31$. The element $\zeta$ has
degree two over $M$, being nonreal and satisfying $Z^2-rZ+1=0$.
Thus $[M:\Q]=15$ and $M$ is the fixed field of complex conjugation.
The automorphisms $\zeta\mapsto\zeta^a$ restrict to automorphisms of
$M$. Two such restrictions agree exactly when their exponents agree
up to sign modulo $31$. This identifies $\operatorname{Gal}(M/\Q)$
with $(\Z/31\Z)^\times/\{\pm1\}$. We number the embeddings $\sigma_j$
by
\[
       \sigma_j(r)=r_j=2\cos(2\pi j/31),\qquad 1\le j\le15 .
\]
For the cyclotomic ramification facts used below see also
\cite[Proposition~6.2]{MilneANT}.

\begin{prop}\label{rootfield}
For each sign put $\theta_\pm=-3/(2\pm r)$ and
$\theta_{\pm,j}=\sigma_j(\theta_\pm)$. The polynomial $f_\pm$ is
the minimal polynomial of $\theta_\pm$ and splits over $M$. We have
\[
 f_+\in\Z[X],\quad 31f_-\in\Z[X],\qquad
 \disc(f_+)=3^{210}31^{14},\quad \disc(f_-)=3^{210}/31^{14}.
\]
As $j$ increases, the roots $\theta_{+,j}$ strictly decrease and
the roots $\theta_{-,j}$ strictly increase.
\end{prop}
\begin{proof}
Write $X=(R^2-3)/4$ in the defining sums
\eqref{fplus} and \eqref{fminus}. Adding and subtracting the two
binomial expansions gives
\begin{align*}
 2R\,4^{15} f_+(X)&=(R+\sqrt3)^{31}+(R-\sqrt3)^{31},\\
 2\sqrt3\cdot31\cdot4^{15} f_-(X)&=(R+\sqrt3)^{31}-(R-\sqrt3)^{31}.
\end{align*}
For $\omega\notin\{0,1,-1\}$ set $R=\sqrt3(\omega+1)/(\omega-1)$.
Then $R\ne0$, $R-\sqrt3\ne0$ and
\[
 \frac{R+\sqrt3}{R-\sqrt3}=\omega,\qquad
 X=\frac{3\omega}{(\omega-1)^2}
   =\frac{3}{\omega+\omega^{-1}-2}.
\]
Taking $\omega=-\zeta^j$ makes the first right side zero and gives
$X=\theta_{+,j}$. Taking $\omega=\zeta^j$ gives the second set of
roots. The inverse formulae $r=-3/\theta_+-2=2+3/\theta_-$ show that
each root with $j=1$ generates $M$. Both polynomials are monic of
degree fifteen, so they are the asserted minimal polynomials.
Since $2>r_1>\cdots>r_{15}>-2$, both denominators are positive and
their orders are opposite. The function $t\mapsto-3/t$ increases
on the positive real axis, giving the orders in the statement.

To account for the denominators let $\Psi(T)=\prod_j(T-r_j)$.
Pairing $\zeta^j$ with $\zeta^{-j}$ gives
$\Phi_{31}(Z)=Z^{15}\Psi(Z+Z^{-1})$. Evaluating at $1$ and $-1$
yields
\[
 \prod_j(2-r_j)=31,\qquad \prod_j(2+r_j)=1.
\]
The products $\prod_j((2\pm r_j)X+3)$ have integral coefficients,
since all coefficients are Galois-invariant algebraic integers.
Their roots and leading coefficients identify them with $f_+$ and
$31f_-$, respectively.

At a root $\eta$ of $\Phi_{31}$ differentiation gives
$\Phi_{31}'(\eta)=31\eta^{30}/(\eta-1)$. The product of the absolute
values of these derivatives is $31^{30}/\Phi_{31}(1)=31^{29}$.
In the factorisation into quadratics $Z^2-r_j Z+1$ the product of
the absolute discriminants is $\prod_j(4-r_j^2)=31$. At a root of
the $i$th quadratic the $j$th evaluates to $(r_i-r_j)Z$. The
product of the two roots is one, so the resultant is $(r_i-r_j)^2$.
The squared cross differences between pairs of quadratics therefore
give
\[
     31^{29}=31\prod_{i<j}(r_i-r_j)^4=31(\disc\Psi)^2 .
\]
All $r_j$ are real and distinct, giving $\disc\Psi=31^{14}$.
Finally each difference of transformed roots has square
$9(r_i-r_j)^2/((2\pm r_i)^2(2\pm r_j)^2)$. Each denominator occurs
in fourteen pairs. Multiplication gives
\[
 \disc(f_\pm)=
 \frac{3^{2\binom{15}{2}}\disc\Psi}{\bigl(\prod_j(2\pm r_j)\bigr)^{28}},
\]
as required.
\end{proof}

\subsection{Branch points and genus}
For the rest of the proof write $f,C,J,\theta,\infty$ for the objects
attached to one sign whenever the argument treats both signs alike.
Over an algebraic closure the map $X\colon C\to\PP^1$ has degree
two. Each simple root of $f$ gives ramification index two, and away
from the roots the derivative $2Y$ is nonzero on the affine chart.
At infinity put $u=1/X$ and $v=Y/X^8$. Then
$v^2=u(u^{15}f(1/u))$, where the factor in parentheses takes the
value one at $u=0$. The unique point over infinity is therefore
rational and smooth, with local parameter $v$ and $u$ of order two.
All sixteen ramification points are tame. Riemann--Hurwitz
\cite[Tag~0C1F]{Stacks} gives $2g-2=2(-2)+16=12$, so $g=7$.
The rational point at infinity gives the base point for the map
$P\mapsto[P-\infty]$ to $J$.

\section{Global restrictions on the Kummer image}\label{global}
A rational point imposes conditions in the completions of $M$ through
its divisor class. The finite valuations will reduce the possible
global classes to units. The real ordering from
Proposition~\ref{rootfield} will then restrict their signs to seven
independent pairs. We make both reductions for the full Selmer group
so that they also apply in \sref{selmer}.

\subsection{Descent by two}
For a field $k$ containing $\Q$ define the finite product of fields
$M_k=M\otimes_\Q k\simeq k[X]/(f)$, with $X$ mapping to $\theta$.
Let $N$ be the product of their norms to $k$ and put
\[
 \mathcal H_k=\ker\left(M_k^\times/M_k^{\times2}
               \xrightarrow{\,N\,} k^\times/k^{\times2}\right).
\]
The odd-degree descent of \cite[Lemma~4.1 and Proposition~4.2]{Stoll}
identifies $H^1(k,J[2])$ with $\mathcal H_k$. The integral monic
model used there is available also for the minus sign. Indeed
$X'=31^2X$, $Y'=31^{15}Y$ give the polynomial
$31^{30}f_-(X'/31^2)$. Its leading coefficient is one and its
coefficient of degree $i<15$ is integral since $30-2i\ge2$ and
$31f_-\in\Z[X]$. Under this isomorphism a root becomes $31^2\theta_-$
and a difference $X-\theta_-$ is multiplied by a square. Thus the
same formulae apply in our original coordinates.

For clarity, let $\overline k$ be an algebraic closure of $k$ and
write $W_\alpha=(\alpha,0)$ for each root $\alpha$ in $\overline k$.
The divisors of $X-\alpha$ and $Y$ are $2W_\alpha-2\infty$ and
$\sum_\alpha W_\alpha-15\infty$. By \cite[Lemma~4.3]{Stoll}
the fifteen classes $[W_\alpha-\infty]$ generate $J[2](\overline k)$
with the single relation that their sum vanishes. In multiplicative
sign coordinates this is the quotient of $\{\pm1\}^{15}$ by the
diagonal. The product of the coordinates splits by the diagonal
since $15$ is odd. In particular each coset has exactly one member
of product one. This explains the norm kernel above, as in
\cite[proof of Proposition~3.4]{Schaefer} with $p=2$.

Under this identification the connecting map for multiplication by
two is an injection
\[
 \delta_k\colon J(k)/2J(k)\hookrightarrow\mathcal H_k .
\]
We also use $\delta_k$ on $J(k)$ by composition with the quotient.
It commutes with extension of fields. If $\operatorname{res}_v$
denotes restriction to a completion $\Q_v$, the Selmer condition is
\begin{equation}\label{selmercondition}
 \Sel_2(J/\Q)=
 \{\eta\in\mathcal H_\Q\mid
   \operatorname{res}_v\eta\in\delta_{\Q_v}(J(\Q_v))
            \text{ for every place }v\}.
\end{equation}
For a closed affine point $P$ with residue field $k_P=k(P)$, degree
$d=[k_P:k]$ and $Y(P)\ne0$, the divisor formula of
\cite[Lemma~4.3 and pp.~267--268]{Stoll} gives
\begin{equation}\label{closedpointnorm}
 \delta_k([P-d\infty])
   =N_{M_k\otimes_k k_P/M_k}\bigl(X(P)-\theta\bigr)
       \pmod{M_k^{\times2}} .
\end{equation}
Here $P$ as a divisor denotes the sum of its geometric conjugates.
The norm is precisely the product of their differences with $\theta$.
Its norm down to $k$ is $N_{k_P/k}(f(X(P)))=N_{k_P/k}(Y(P))^2$.

For the branch points write $f=\prod_{i=1}^{m}L_i$ over $k$, with
the $L_i$ monic and irreducible. The classes
\[
 T_i=\left[\sum_{L_i(\alpha)=0}W_\alpha-(\deg L_i)\infty\right]
\]
generate $J(k)[2]$ with the single relation $\sum_i T_i=0$.
Indeed Galois invariance of the unique product-one representative
means its coordinates are constant on the root orbits. In particular
$J(\Q)[2]=0$ by Proposition~\ref{rootfield}. If $h_i=f/L_i$, then
\cite[Lemma~4.3(2)]{Stoll} gives
\begin{equation}\label{branchformula}
 \delta_k(T_i)=(-1)^{\deg L_i}L_i(\theta)
                    +(-1)^{\deg h_i}h_i(\theta)
                    \pmod{M_k^{\times2}} .
\end{equation}
Only one summand is nonzero in each field component. Equivalently,
in the product of the differences $\alpha-\theta$, replace a zero
factor at $\theta=\alpha$ by $f'(\alpha)$. In that component the
other differences give $(-1)^{\deg L_i-1}L_i'(\alpha)$, so the
replacement contributes $(-1)^{\deg h_i}h_i(\alpha)$ after removal
of the square $L_i'(\alpha)^2$.

For $k=\Q_\ell$ the dimension formula
\cite[Lemma~4.4(1)]{Stoll} now reads
\begin{equation}\label{localdimension}
 \dim_{\F_2}J(k)/2J(k)=
 \begin{cases}
    m-1,&\ell\ne2,\\
    m-1+7,&\ell=2 .
 \end{cases}
\end{equation}
The extra seven dimensions at $2$ explain why a test of valuations
alone cannot supply the local condition needed for Theorem~\ref{C}.

\subsection{Finite valuations}
Let $\OO_M$ denote the ring of integers of $M$. For a finite
extension of a local field we use its own additive valuation with
value group $\Z$. The parity of this valuation is well defined on
square classes.

\begin{lem}\label{vals}
For every rational prime $\ell$, every component of a class in
$\delta_{\Q_\ell}(J(\Q_\ell))$ has even valuation. Every element of
$\Sel_2(J/\Q)$, and hence every element of $\delta_\Q(J(\Q))$,
is represented by a unit of $\OO_M$.
\end{lem}
\begin{proof}
Suppose first that $\ell\notin\{3,31\}$, and put $k=\Q_\ell$.
Proposition~\ref{rootfield} gives a monic polynomial integral at
$\ell$ with unit discriminant. Its roots are integral and all their
pairwise differences are units. In a finite unramified extension
whose residue field splits the reduction, all
the roots lift by \cite[Proposition~7.31]{MilneANT}. These assertions hold also at $\ell=2$.

By \cite[Lemma~6.1]{Stoll} it suffices to consider classes of
closed points of degree at most seven with the degree subtracted
at infinity. Infinity contributes the identity. A branch orbit
contributes units by \eqref{branchformula}, since all its differences
with the complementary roots are units. For any other closed point
use \eqref{closedpointnorm} and put $\xi=X(P)$. In each component
of $M_k\otimes_k k_P$, adjoining the remaining roots gives an
unramified extension, since the unit-discriminant argument works
over that component too. We may therefore compute the normalised
valuation $v$ there without changing the valuation of $\xi-\theta$.

If $v(\xi)<0$, each factor $\xi-\alpha$ has valuation $v(\xi)$.
Thus $2v(Y(P))=15v(\xi)$, so $v(\xi)$ is even. If $v(\xi)\ge0$,
at most one $\xi-\alpha$ has positive valuation. Such a valuation
must equal the valuation of the product $Y(P)^2$ and is again even.
For a norm from a finite extension of local fields the valuation
is multiplied by the residue degree, as follows by taking the norm
of the principal ideal. The product of the component norms adds
these even integers. This proves the assertion over $k$.

At $3$ and $31$ it suffices to use the square norm. To see this at
$3$, the reduction of $\zeta$ has exact order $31$ since
$\Phi_{31}(1)=31$ is a $3$-adic unit. Frobenius on the reduction of
$r$ acts by cubing the two summands. Its orbit length is the least
$d>0$ for which $3^d\equiv\pm1\bmod31$, since the two summands
are the roots of $Z^2-rZ+1$. The residues of $3^d$ for
$d=1,3,5,15$ are $3,27,26,-1$, respectively. Thus the length is
$15$, forcing a single prime of $M$ above $3$ of residue degree
$15$. At $31$ the Eisenstein polynomial $\Phi_{31}(1+Z)$ gives
total ramification in $\Q(\zeta)$ and hence in $M$. Here the unique
prime has residue degree one. In either case, writing $\mathfrak p$
for the prime above $\ell$ and $d_{\mathfrak p}$ for its residue
degree, we obtain
\[
 v_\ell\bigl(N_{M_{\Q_\ell}/\Q_\ell}(\alpha)\bigr)
            =d_{\mathfrak p}v_{\mathfrak p}(\alpha).
\]
The left side is even for every representative of a class in
$\mathcal H_{\Q_\ell}$ and $d_{\mathfrak p}$ is odd. This also
handles the denominator of $f_-$ at $31$.

Now take $\alpha\in M^\times$ representing a Selmer class.
By \eqref{selmercondition} each valuation of $\alpha$ is even,
so $(\alpha)=\mathfrak a^2$ for a fractional ideal $\mathfrak a$.
The real cyclic field $M$ has degree $15$ and conductor $31$.
Indeed it lies in $\Q(\zeta)$ and is ramified at $31$, so no smaller
cyclotomic conductor is possible. Masley's table
\cite[Table~2, p.~314, row $(31,15)$]{Masley} gives class number one.
Writing $\mathfrak a=(\beta)$ gives $\alpha/\beta^2\in\OO_M^\times$.
Compatibility of the Kummer maps puts every rational image in the
Selmer group, proving the last assertion.
\end{proof}

\subsection{Real components and the order of the pairs}
We encode a negative sign by $1$ and a positive sign by $0$ in
$\F_2$. The signature of an element of $M^\times$ is the vector
of its signs in the order $\sigma_1,\ldots,\sigma_{15}$.
To determine which signatures are possible, first list the roots
in \emph{decreasing} order. A real nonbranch point has as many
negative coordinates in $X-\theta$ as there are roots larger than
$X$. This number is even because $f(X)=Y^2>0$. Conversely, for
each $i=1,\ldots,7$ choose $X$ strictly between the roots in positions
$2i$ and $2i+1$ in this order. Then $f(X)>0$, giving a point whose
signature has precisely its first $2i$ entries equal to one.
These signatures span the real image by
\cite[Lemma~4.8]{Stoll}. Indeed the image is generated by real
points and constant on each connected component, and each finite
branch point is approached from an interval with $f>0$.

Adding successive initial segments gives the disjoint pairs of
consecutive coordinates. In embedding order the minus roots run
in the reverse direction, so that the first pair in decreasing
root order is $(15,14)$ for that curve. Listing the pairs in order
of increasing smaller index, the two bases are
\begin{equation}\label{signpairs}
\begin{array}{cl}
+ &(1,2),(3,4),(5,6),(7,8),(9,10),(11,12),(13,14),\\
- &(2,3),(4,5),(6,7),(8,9),(10,11),(12,13),(14,15).
\end{array}
\end{equation}
Here $(i,j)$ denotes a vector supported exactly on $i$ and $j$.
Disjoint support proves independence in each row.

\subsection{Lifting signatures to global units}
The last step is to show that a signature specifies a unique unit
class. Consider the ordered list
\begin{equation}\label{units}
 -1,\ c_3,c_5,\ldots,c_{29},\qquad
 c_k=1+\sum_{a=1}^{(k-1)/2}(\zeta^a+\zeta^{-a}).
\end{equation}
Each $c_k$ is an algebraic integer in $M$. The geometric sum gives
$c_k=\zeta^{-(k-1)/2}(1-\zeta^k)/(1-\zeta)$, of absolute norm one
in $\Q(\zeta)$ by conjugacy of $\zeta^k$ and $\zeta$. Thus $c_k$
is a unit in $\OO_M$. Moreover
\[
 \sigma_j(c_k)=\frac{\sin(\pi jk/31)}{\sin(\pi j/31)},\qquad
 \text{sign bit at }j=\lfloor jk/31\rfloor\bmod2 .
\]
We give a short verification that these columns and the all-ones
column form a basis. For the index set $I=\{9,15,19,21,23,27,29\}$
the successive values of $\sum_{k\in I}\lfloor jk/31\rfloor$ are
\[
       0,\ 5,\ 10,\ 14,\ 20,\ 24,\ 30,\ 32,\ 38,\ 42,\
           48,\ 52,\ 56,\ 62,\ 68 .
\]
The product $\prod_{k\in I}c_k$ is negative at just the second
embedding. All its conjugates belong to the subgroup generated by
\eqref{units}. To verify this, extend the geometric quotient defining
$c_b$ to every odd integer $b$ prime to $31$, so $c_1=1$,
$c_{b+62}=c_b$ and $c_{-b}=-c_b$. For each automorphism choose
an odd representative $a$ of its exponent modulo $31$.
Substituting $\zeta^a$ for $\zeta$ sends $c_k$ to $c_{ak}/c_a$.
Reducing the indices modulo $62$ up to sign expresses this quotient
in the indicated subgroup. Since the Galois group acts transitively
on the embeddings, all fifteen single-coordinate signatures occur.
This proves the basis assertion.

Dirichlet's unit theorem \cite[Theorem~5.1]{MilneANT} gives rank
fourteen, and $M$ has only the roots of unity $\pm1$. Thus
$\OO_M^\times/(\OO_M^\times)^2$ has dimension fifteen and its
surjective signature map is an isomorphism. This space embeds in
$M^\times/M^{\times2}$ because a square root in $M$ of a unit has
all finite valuations zero. Let $u_{\pm,j}$ be the unit class
corresponding to the $j$th pair of the appropriate row of
\eqref{signpairs}, and denote the space spanned by those seven
classes by $\mathcal U_\pm$. Each representative unit has norm
$+1$, since the norm is a signed unit of $\Z$ and the number of
negative signs is even. Lemma~\ref{vals} and the real calculation
therefore give
\begin{equation}\label{globalbound}
 \delta_\Q(J_\pm(\Q))\ \subseteq\ \Sel_2(J_\pm/\Q)\
                     \subseteq\ \mathcal U_\pm .
\end{equation}
For example $-c_7c_9c_{11}c_{13}c_{19}c_{21}$ has negative signs
only at $1,2$, so it represents $u_{+,1}$. The local test in
\sref{binary} will compare all seven classes for each sign with a
half of a point class, which we now construct.

\section{Constructing one local half on each curve}\label{half}
We now work over $\Q_2$ with either sign fixed. At $X_*=1/4$ the
class of a point relative to infinity will be divisible by two.
To use this fact in the descent, we also need the square class of
one of its halves. We construct a divisor for that half and compute
its Kummer image without approximating any individual branch point.

\subsection{An explicit square root}
By Proposition~\ref{rootfield}, $f$ is monic over $\Z_2$ with odd
discriminant. Write
\[
 \mathcal A=\Z_2[X]/(f),\qquad \vartheta=X\bmod f.
\]
This finite free algebra is a product of unramified rings of integers.
The map $\vartheta\mapsto\theta$ identifies
$\mathcal A[1/2]$ with $M_{\Q_2}$. In particular, a square root
$\rho$ of $1-4\vartheta$ in $\mathcal A$ gives a square root
$\rho/2$ of $X_*-\theta$ in $M_{\Q_2}$. Its norm is a square root
of $f(X_*)$, since $f$ is monic. As $v_2(X_*)=-2$, the leading
term of $f(X_*)$ has valuation $-30$, strictly below the others.
Thus the norm is nonzero.

To construct $\rho$, write it as $1+2d$. The equation for $d$ is
$d^2+d+\vartheta=0$. Reducing the coefficients of either polynomial
in \eqref{fplus} and \eqref{fminus} after cancellation gives
\begin{align*}
 \bar f(X)&=X^{15}+X^7+X^3+X+1\\
 &=(X^5+X^2+1)(X^5+X^3+1)(X^5+X^3+X^2+X+1).
\end{align*}
The choice $d_0=\vartheta^8+\vartheta^2$ works modulo $2$ because
\[
 (X^8+X^2)^2+(X^8+X^2)+X=X\bar f(X)
                  \quad\text{in }\F_2[X].
\]
Consequently $\rho_3=1+2d_0$ solves the square equation modulo $8$.
For $k\ge3$ define inductively
\begin{equation}\label{lift}
 e_k=\frac{\rho_k^2-1+4\vartheta}{2^k}\bmod2,\qquad
 \rho_{k+1}=\rho_k+2^{k-1}\widetilde e_k ,
\end{equation}
where $\widetilde e_k$ lifts the coefficients of $e_k$ to $0$ or $1$
in the power basis. If the numerator is divisible by $2^k$, then
\[
 \rho_{k+1}^2-\rho_k^2
 =2^k\rho_k\widetilde e_k+2^{2k-2}\widetilde e_k^2
 \equiv 2^k\widetilde e_k\pmod {2^{k+1}},
\]
since $\rho_k\equiv1\bmod2$ and $2k-2\ge k+1$. Adding this to the
old error kills its residue modulo $2^{k+1}$. This proves inductively
that \eqref{lift} is defined at every step. Completeness of $\mathcal A$
gives a limit $\rho$ with $\rho^2=1-4\vartheta$. The correction at
step $k$ starts at $2^{k-1}$, so the precision of the root itself is
$\rho\equiv\rho_k\bmod 2^{k-1}$.

\subsection{The divisor polynomial and its precision}
The passage from square roots to halves follows the construction of
Zarhin \cite[Theorem~3.2]{Zarhin}. We give the divisor calculation
to fix the choice of sign and to track the powers of $2$ in the
coefficients. Let $\beta_1,\ldots,\beta_{15}$ be the roots of $f$ in
a splitting field over $\Q_2$. For each $j$ let $s_j^*$ be the image
of $\rho/2$ under evaluation at $\vartheta=\beta_j$. Then
$(s_j^*)^2=X_*-\beta_j$. The Galois group permutes the pairs
$(\beta_j,s_j^*)$, so the polynomial on the left below has coefficients
in $\Q_2$. Separate its even and odd powers of $S$ using $X=X_*-S^2$,
\begin{equation}\label{evenodd}
 \prod_{j=1}^{15}(s_j^*+S)=V_*(X)+S H(X).
\end{equation}
Both $V_*$ and $H$ have degree at most seven. The term $S^{15}$
gives $H$ degree seven and leading coefficient $-1$. Multiplying
by the value at $-S$ gives
\begin{equation}\label{splitidentity}
 f(X)=V_*(X)^2+(X-X_*)H(X)^2 ,
\end{equation}
because $(s_j^*)^2-S^2=X-\beta_j$ for every $j$.
In particular $V_*(X_*)=\prod_j s_j^*$. In Zarhin's convention the
product of the roots is the negative of the ordinate. Our roots
therefore correspond to the point with ordinate $-V_*(X_*)$.
We will negate the divisor class to obtain a half for the other point.

Only $H$ is needed for the Kummer computation. Write
$\sum_{i=0}^{15}\gamma_i Z^{15-i}$ for the characteristic polynomial
of multiplication by $\rho$ on $\mathcal A$. Over the splitting
field this map is diagonal with entries $2s_j^*$. Its coefficient
$\gamma_{2j}$ is $2^{2j}$ times the elementary symmetric function of
degree $2j$ in the $s_i^*$. The corresponding term in \eqref{evenodd}
has power $S^{15-2j}$. Extracting $S$ and substituting
$S^2=(1-4X)/4$ yields
\begin{equation}\label{Hformula}
 H(X)=2^{-14}\sum_{j=0}^{7}\gamma_{2j}(1-4X)^{7-j}.
\end{equation}

For a finite check, carry out \eqref{lift} up to $\rho_{21}$ in
$\mathcal A/2^{21}\mathcal A$. The columns of its multiplication
matrix are the coefficients of $\vartheta^j\rho_{21}$ for $0\le j<15$,
reduced modulo $f$. Each entry agrees with that for $\rho$ modulo
$2^{20}$. The same holds for the characteristic coefficients, which
are integral polynomials in the matrix entries. In increasing order of
$j$ the residues of $\gamma_{2j}$ modulo $2^{20}$ are
\[
\begin{array}{@{}c|rrrrrrrr@{}}
 +&1&328185&163093&130909&808995&887531&456455&731007\\
 -&1&722393&902485&318973&1037731&175627&818503&939487
\end{array}
\]
For $0\le k\le7$ the numerator of the coefficient of $X^k$ in
\eqref{Hformula} is
$(-4)^k\sum_{j=0}^{7-k}\binom{7-j}{k}\gamma_{2j}$.
Substitution gives multiples of $2^{14}$ in all eight positions of
each row. For instance the constant numerators from these residues are
$214\cdot2^{14}$ and $300\cdot2^{14}$. Thus $H$ is integral and
division leaves six reliable binary digits. The three needed below give
\begin{equation}\label{Hlist}
\begin{array}{c|rrrrrrrr}
 &1&X&X^2&X^3&X^4&X^5&X^6&X^7\\
\hline
 H_+&6&7&4&0&2&0&0&7\\
 H_-&4&3&4&0&2&0&0&7
\end{array}
\qquad(\bmod 8).
\end{equation}

The complementary coefficients provide a check on the division by
$2^{14}$. Selecting $2j+1$ constant factors in \eqref{evenodd} leaves
$S^{14-2j}$. Odd elementary symmetric functions occur with a minus
sign in the characteristic polynomial, so
\[
 2V_*(X)=-2^{-14}\sum_{j=0}^7\gamma_{2j+1}(1-4X)^{7-j}.
\]
In fact $2V_*$ is integral. By \eqref{splitidentity} its square equals
$4f-(4X-1)H^2$, which has integral coefficients. If any coefficient
of $2V_*$ had negative valuation, multiplying by the smallest power
of two that clears the denominators would give a polynomial nonzero
modulo two whose square is zero modulo two, an impossibility.
Thus both sides of this identity can be checked modulo $2^6$ using
the same precision as in \eqref{Hformula}.

\subsection{Multiplicities and the Kummer image}
For both signs $\bar H=X^7+X=X(X^3+1)^2$. The polynomial $\bar f$
takes value $1$ at $0$ and at $1$, and has remainder $1$ modulo
$X^2+X+1$. Thus $H$ and $f$ have unit resultant, and $H(\theta)$
is a unit in $\mathcal A$. Also $H(X_*)\ne0$, since the term of
degree seven has valuation $-14$ there and every other term has
valuation at least $-12$. These two facts separate the zeros of
$H$ from the branch points and from the fibre of $X_*$.

\begin{prop}\label{halfprop}
Put $P_*=(X_*,V_*(X_*))$. For each distinct root $\xi$ of $H$ let
$m_\xi$ be its multiplicity, and put
\[
 D_*=\sum_{\xi}m_\xi\,(\xi,V_*(\xi)),\qquad
 B_*=-[D_*-7\infty].
\]
Then $B_*\in J(\Q_2)$ and
\begin{equation}\label{halfclaim}
 2B_*=[P_*-\infty],\qquad
 \delta_{\Q_2}(B_*)=H(\theta)\pmod{M_{\Q_2}^{\times2}}.
\end{equation}
\end{prop}
\begin{proof}
Identity \eqref{splitidentity} places all the indicated points on
$C$. The divisor $D_*$ is Galois invariant because $H,V_*$ are
defined over $\Q_2$. At $(\xi,V_*(\xi))$ we have $V_*(\xi)\ne0$.
Hence $X-\xi$ is a local parameter and $Y+V_*(X)$ is a unit in
the local ring of the curve. The factorisation
\[
 (Y-V_*(X))(Y+V_*(X))=(X-X_*)H(X)^2
\]
shows that $Y-V_*(X)$ has order $2m_\xi$ there. At $P_*$ the same
factorisation gives order one, since $H(X_*)V_*(X_*)\ne0$.
At infinity $X$ has pole order two and $Y$ pole order fifteen,
whereas $V_*(X)$ has pole order at most fourteen. The zeros already
have total degree $2\cdot7+1=15$. We obtain
\[
 \operatorname{div}(Y-V_*)=2D_*+P_*-15\infty.
\]
Taking classes gives $2[D_*-7\infty]=-[P_*-\infty]$, as required.

The classes of $B_*$ and $-B_*$ agree modulo doubles. Applying the
evaluation in \sref{global} to each orbit in $D_*$ therefore gives
\[
 \delta_{\Q_2}(B_*)=\prod_{\xi}(\xi-\theta)^{m_\xi}
                    =H(\theta)\pmod{M_{\Q_2}^{\times2}}.
\]
The last equality uses the leading coefficient $-1$ and the odd
degree of $H$.
\end{proof}

\section{Local coordinates and the two separation certificates}\label{binary}
There are two tests to make at $2$. First, the images of the seven
global units must remain independent and have trivial intersection with
the images of local $2$-torsion. Second, adding any local $2$-torsion
class to $B_*$ must leave its image outside the global unit space.
We describe coordinates in which both tests reduce to binary linear
algebra. The same coordinates will be used for the integral residue
classes and the full Selmer calculation.

\subsection{The three local factors}
Each quintic in the factorisation of $\bar f$ in \sref{half} is
irreducible. Indeed none has a root in $\F_2$, and their remainders
modulo $X^2+X+1$, in the order displayed there, are $1,X+1,X$.
A reducible quintic would have a factor of degree at most two.
Lifting coprime factors by \cite[Theorem~7.33]{MilneANT}
therefore gives three distinct monic factors
$f=L_1L_2L_3$ over $\Z_2$. We fix their order by the following
residues. The entries are the five coefficients below the leading
term, in ascending degree.
\begin{equation}\label{factors}
\begin{array}{@{}c|rrrrr@{\qquad}c|rrrrr@{}}
 &1&X&X^2&X^3&X^4&&1&X&X^2&X^3&X^4\\
\hline
 L_{+,1}&3&6&3&4&4&L_{-,1}&5&2&5&0&4\\
 L_{+,2}&3&4&0&5&6&L_{-,2}&5&7&7&3&2\\
 L_{+,3}&3&3&1&7&6&L_{-,3}&5&0&0&5&2
\end{array}\qquad(\bmod 8).
\end{equation}
The last two reductions modulo $2$ occur in opposite orders for the
two signs. For a direct verification, multiply the three monic
polynomials in each column group modulo $8$ and compare with $f$.
To derive the table, let $L_i^{(m)}$ be monic quintics with
$\prod_i L_i^{(m)}\equiv f\bmod m$, starting at $m=2$. Put
\[
 E_m=\frac{f-\prod_j L_j^{(m)}}{m}\bmod2,\qquad
 \Delta_i\equiv E_m\left(\prod_{j\ne i}L_j^{(m)}\right)^{-1}
                       \pmod{(2,L_i^{(m)})},\qquad \deg\Delta_i<5.
\]
The inverses exist by coprimality. The polynomial
$\sum_i\Delta_i\prod_{j\ne i}L_j^{(m)}$ agrees with $E_m$ modulo each
$\bar L_i$. Both have degree less than fifteen, hence they coincide
over $\F_2$. Lifting the coefficients of $\Delta_i$ to $0,1$ and
setting $L_i^{(2m)}=L_i^{(m)}+m\Delta_i$ now gives the product modulo $2m$.
Doing this for $m=2,4$ gives \eqref{factors}.

\subsection{Six coordinates for each unit square class}
Write $R_i=\Z_2[X]/(L_i)$, $\vartheta_i=X\bmod L_i$ and
$N_i=N_{R_i/\Z_2}$. The Chinese remainder theorem identifies
$\mathcal A$ with $\prod_i R_i$, taking $\vartheta$ to
$(\vartheta_i)_i$. Each $R_i$ has residue field of order $32$.
By the valuation argument of Lemma~\ref{vals}, every local Kummer
class has a unit representative in each component. Two such
representatives differ by a square in the fraction field precisely
when they differ by a unit square, since a square root of a unit has
valuation zero.

\begin{lem}\label{bits}
For $v\in R_i^\times$ the map
\begin{equation}\label{bmap}
 v\longmapsto
 \left(\frac{v^{31}-1}{2}\bmod2,\quad
       \frac{N_i(v)^2-1}{8}\bmod2\right)
 \quad\in\quad (R_i/2R_i)\oplus\F_2
\end{equation}
depends only on $v\bmod8$ and induces an isomorphism of
$R_i^\times/R_i^{\times2}$ with the indicated additive group.
\end{lem}
\begin{proof}
Every nonzero residue raised to the power $31$ is one, and every
odd $2$-adic integer has square congruent to one modulo $8$.
Both quotients are thus integral. Multiplication of elements
$1+2a$ and $1+2b$ adds their coefficients of $2$ modulo $2$,
and the same holds for $1+8a$ and $1+8b$ at the coefficient of $8$.
Using multiplicativity of the norm gives additivity in both
coordinates, so the map kills squares. The first coordinate only
requires $v\bmod4$. The determinant defining $N_i(v)$ is known
modulo $8$ from $v\bmod8$, and changing the norm by $8c$ changes
its square by a multiple of $16$.

Suppose both coordinates vanish. Write $v^{31}=1+4a$. Expanding the
determinant of the identity plus four times multiplication by $a$
gives
\[
 N_i(v)^{31}\equiv1+4\Tr_{R_i/\Z_2}(a)\pmod8.
\]
The second coordinate implies $N_i(v)^2\equiv1\bmod16$, hence
$N_i(v)\equiv\pm1\bmod8$. The displayed congruence shows that its
$31$st power is $1\bmod4$, excluding the minus sign. Therefore
$\bar a$ has trace zero over $\F_2$. Here reduction of the matrix
trace gives the residue field trace. The map $b\mapsto b^2+b$ on
the residue field has kernel $\{0,1\}$ and image of trace zero.
Since the trace of $1$ is $5\bmod2=1$, both the image and the
trace kernel have dimension four. Choose $b\in R_i$ with
$b^2+b\equiv a\bmod2$. Then $(1+2b)^2\equiv v^{31}\bmod8$.

At $1+2b$ the derivative of $Z^2-v^{31}$ has valuation one,
and the value has valuation at least three. The inequality
$3>2\cdot1$ in Newton's lemma \cite[Theorem~7.32]{MilneANT}
gives $w_0\in R_i^\times$ with $w_0^2=v^{31}$.
Consequently $v=(w_0/v^{15})^2$, proving injectivity on square classes.

For surjectivity, $1+2a$ has first coordinate $\bar a$ by binomial
expansion. The scalar $5$ has first coordinate zero, while its norm
is $5^5\equiv5\bmod8$, giving second coordinate one. Multiplication
by $5$ can thus adjust the last coordinate independently.
\end{proof}

Express the first entry of \eqref{bmap} in the residue basis
$1,\bar\vartheta_i,\ldots,\bar\vartheta_i^4$ and append the norm bit.
Concatenating the three blocks in \eqref{factors} order defines
\[
 \lambda\colon \mathcal A^\times/\mathcal A^{\times2}
                      \longrightarrow\F_2^{18},\qquad
 \Lambda(B)=\lambda(\delta_{\Q_2}(B))\quad (B\in J(\Q_2)).
\]
For a global unit class $u$ we write $\lambda(u)$ after localisation.
For any length $m$ we represent $(b_0,\ldots,b_{m-1})$ by
$\sum_{j=0}^{m-1}2^jb_j$, so the first entry of the first block has
weight one. Addition is bitwise exclusive or, and the dot product
is the parity of the number of common set bits.

\subsection{Evaluating the three types of classes}
For the global units we recover the image $r^{(i)}$ of $r$ in $R_i$
from Proposition~\ref{rootfield}. It is $-3/\vartheta_i-2$ for
$C_+$ and $2+3/\vartheta_i$ for $C_-$. The division is valid since
all constant coefficients in \eqref{factors} are odd. Define
\[
 p_0(Z)=2,\qquad p_1(Z)=Z,\qquad
 p_{j+1}(Z)=Zp_j(Z)-p_{j-1}(Z)\quad(j\ge1).
\]
Multiplying $\zeta^j+\zeta^{-j}$ by $r$ shows inductively that
$p_j(r)=\zeta^j+\zeta^{-j}$. Thus \eqref{units} can be evaluated in
$R_i/8R_i$ using only addition and multiplication after the initial
inversion. The norm bit comes from the determinant of multiplication
on the power basis of $R_i$ reduced modulo $8$.

In the next table each product column encodes the exponents $0,1$
on the ordered list \eqref{units}. Multiplying the sign matrix of
\sref{global} by that exponent vector recovers the indicated pair
in \eqref{signpairs}. For example, $1657$ selects indices
$0,3,4,5,6,9,10$, giving $-c_7c_9c_{11}c_{13}c_{19}c_{21}$.
Its negative embeddings are precisely the first two.
\begin{equation}\label{unitvectors}
\begin{array}{@{}c|rr|rr@{}}
\toprule
 j&\text{product }+&\lambda(u_{+,j})&\text{product }-&\lambda(u_{-,j})\\
\midrule
1&1657&16655&29668&219604\\
2&26064&155103&19214&169829\\
3&6100&136099&12290&25739\\
4&30910&203588&16136&217953\\
5&3264&111362&27652&123275\\
6&29818&160305&23662&76586\\
7&7660&227107&28514&244034\\
\bottomrule
\end{array}
\end{equation}

Specialising the torsion classes from \sref{global} gives
\[
 T_i=\left[\sum_{L_i(\beta)=0}(\beta,0)-5\infty\right].
\]
By \cite[Lemma~4.3(2)--(3)]{Stoll}, these generate $J(\Q_2)[2]$
with the single relation $T_1+T_2+T_3=0$. The factors $L_i$ and
$f/L_i$ in \eqref{branchformula} have degrees five and ten.
Thus the representative is $-L_i(\theta)+(f/L_i)(\theta)$.
Exactly one summand vanishes in each component, giving
\begin{equation}\label{torsion}
 \delta_{\Q_2}(T_i)_j=
 \begin{cases}
      -L_i(\vartheta_j)&j\ne i,\\
      \displaystyle\prod_{k\ne i}L_k(\vartheta_i)&j=i
 \end{cases}
 \quad\text{modulo squares}.
\end{equation}
The surviving factors are units by coprimality modulo $2$.

Finally, for $B_*$ we reduce $H$ from \eqref{Hlist} modulo each
$L_i$ and use Proposition~\ref{halfprop}. For example, on $C_+$
the coefficient lists of $v=H(\vartheta_1)$ and $v^{31}$ modulo
$8$ are $(2,3,3,2,5)$ and $(3,0,0,2,4)$. The norm of $v$ is
$5\bmod8$. The first five bits thus encode $1+2^3=9$, and the
last bit contributes $2^5$, giving $41$. The other blocks give
$62$ and $13$, so $\Lambda(B_*)$ is encoded by
$41+2^6\cdot62+2^{12}\cdot13=57257$. On $C_-$ the blocks are
$32,32,0$. We collect the vectors and a linear functional for each
sign, represented by the vector defining its dot product.
\begin{equation}\label{localvectors}
\begin{array}{@{}c|rrrr|r@{}}
\toprule
&\Lambda(T_1)&\Lambda(T_2)&\Lambda(T_3)&\Lambda(B_*)&
\text{separating vector}\\
\midrule
 +&236743&210297&43454&57257&2586\\
 -&208391&160447&89272&2080&2121\\
\bottomrule
\end{array}
\end{equation}

\subsection{Separation and rational divisibility}
The first test concerns all rational divisor classes, whereas the
second singles out the local halves of $[P_*-\infty]$. The following
proposition records the precise conclusions needed to iterate
division by two.

\begin{prop}\label{separate}
For either curve put $G=\lambda(\mathcal U_\pm)$ and
$T=\Lambda(J(\Q_2)[2])$. Then
\[
 \dim G=7,\qquad \dim T=2,\qquad G\cap T=0,\qquad
 \Lambda(B_*)\notin G+T.
\]
The restriction of $\Lambda$ to $J(\Q_2)[2]$ is injective.
A class in $J(\Q)$ divisible by two in $J(\Q_2)$ is divisible by
two in $J(\Q)$.
\end{prop}
\begin{proof}
Take the seven rows of \eqref{unitvectors} for the chosen sign,
then $\Lambda(T_1),\Lambda(T_2)$. For each row, cancel its highest
set bit by adding the stored row with that pivot, repeating until
the result is zero or a new pivot appears. In the latter case
store the resulting row at that pivot. Numbering bits from zero,
the pivot positions in order of insertion are
\[
 \begin{array}{c|rrrrrrr|rr}
  &\multicolumn{7}{c|}{\text{unit rows}}&T_1&T_2\\
 \hline
  +&14&17&11&16&15&13&9&12&8\\
  -&17&16&14&11&13&15&10&12&6
 \end{array}
\]
All nine rows are independent. Since $T_3=T_1+T_2$ and the local
$2$-torsion has dimension two, this proves the dimension and
intersection statements as well as injectivity on the torsion.

The supports of the last column of \eqref{localvectors} are
$\{1,3,4,9,11\}$ and $\{0,3,6,11\}$, respectively. Summing the
bits at the indicated positions modulo two gives zero on each of
the nine rows and one on $\Lambda(B_*)$ for each sign. The resulting
functional vanishes on $G+T$, proving the separation.

Let $B\in J(\Q)$ have a local half. Then $\Lambda(B)=0$.
By \eqref{globalbound}, $\delta_\Q(B)$ lies in $\mathcal U_\pm$.
The seven independent unit rows show that localisation followed by
$\lambda$ is injective there. Functoriality gives
$\lambda(\delta_\Q(B))=\Lambda(B)=0$, so $\delta_\Q(B)$ is trivial.
The kernel of the rational Kummer map is $2J(\Q)$, proving the
last assertion.
\end{proof}

In particular every local half of $[P_*-\infty]$ has image outside
$G$, since two halves differ by an element of $J(\Q_2)[2]$.
The next step relates this one fibre to arbitrary points with
negative $2$-adic valuation of $X$.

\section{Division throughout the disc at infinity}\label{division}
Fix either sign. Proposition~\ref{halfprop} provides a point $P_*$
with $X_*=1/4$ and a class $B_*$ satisfying $2B_*=[P_*-\infty]$.
To use the separation in Proposition~\ref{separate} at a point deeper
in the disc, we must control the class that remains after several
divisions by two. We first calculate the effect of doubling on line
bundles close to the trivial bundle. We then compare the parameter
of a moving point with that of $P_*$. Both calculations take place
on the same model over $\Z_2$.

\subsection{The model and its Picard filtration}
Both polynomials $f$ are monic of degree fifteen and have coefficients
in $\Z_2$ by Proposition~\ref{rootfield}. Glue the chart $Y^2=f(X)$
to the chart at infinity given by
\begin{equation}\label{chart}
 u=1/X,\qquad v=Y/X^8,\qquad
 v^2=uG_0(u),\qquad G_0(u)=u^{15}f(1/u).
\end{equation}
The gluing takes place where $X$ and $u$ are invertible.
The resulting scheme $\mathcal C$ is finite flat of degree two over
$\PP^1_{\Z_2}$, as the two algebras have respective bases $(1,Y)$ and
$(1,v)$. Thus $\mathcal C$ is proper and flat over $\Z_2$ and its
generic fibre is $C$ over $\Q_2$. The special fibre is singular
over an algebraic closure. Indeed the derivative in $Y$ of the affine
equation vanishes there, and $\bar f'$ has degree fourteen. At any
root of $\bar f'$ the corresponding point of the double cover is
singular by the Jacobian criterion. At infinity the situation is
different. Since $G_0(0)=1$, the derivative of
$v^2-uG_0(u)$ with respect to $u$ equals $-1$ along the section
$\infty$ given by $u=v=0$. On the open set where $G_0(u)$ is a unit, set
\begin{equation}\label{parameter}
 \tau=\frac{v}{G_0(u)},\qquad u=\tau^2G_0(u).
\end{equation}
Here $\tau$ generates the ideal of $\infty$ and changes sign under
the hyperelliptic involution.

For $m\ge1$ set $\mathcal S_m=\Z/2^m\Z$ and $\mathcal C_m=\mathcal C\otimes_{\Z_2}\mathcal S_m$.
Use addition for tensor product in the Picard group of line bundles
and set
\[
 \mathcal K_m=\ker\bigl(\Pic(\mathcal C)\longrightarrow
                              \Pic(\mathcal C_m)\bigr).
\]
The first doubling is the delicate one. Squaring $1+2h$ leaves
both $4h$ and $4h^2$ modulo eight. The overlap of the two charts
allows us to compute the class of the quadratic term explicitly.

\begin{lem}\label{filtration}
For every $m\ge1$ one has $2\mathcal K_m=\mathcal K_{m+1}$.
\end{lem}
\begin{proof}
Inside the ring of the overlap on
$\mathcal C_m$, the two chart rings and the overlap ring are
\begin{align*}
 \mathcal R_{X,m}&=\mathcal S_m[X]\oplus Y\mathcal S_m[X],\\
 \mathcal R_{u,m}&=\mathcal S_m[X^{-1}]\oplus YX^{-8}\mathcal S_m[X^{-1}],\\
 \mathcal R_{*,m}&=\mathcal S_m[X,X^{-1}]\oplus Y\mathcal S_m[X,X^{-1}].
\end{align*}
These are additive decompositions with $Y^2=f(X)$. The intersection
of the first two rings is $\mathcal S_m$, so the global units are $\mathcal S_m^\times$
and lift to every higher level.

We first justify passage between all finite levels and the model.
Grothendieck's existence theorem \cite[Tag 088E]{Stacks} applies
because $\mathcal C$ is proper over the complete Noetherian ring
$\Z_2$. It yields
\[
            \Pic(\mathcal C)\ \simeq\
                 \varprojlim_m\Pic(\mathcal C_m).
\]
Indeed, for compatible classes choose representatives and isomorphisms
between each reduction and the preceding representative. The resulting
system and its dual algebraize to coherent sheaves. Their tensor
product is trivial by the compatible evaluation isomorphisms and
full faithfulness, so they are inverse line bundles. For injectivity,
if a bundle is trivial at every finite level, adjust its successive
trivialisations by global units so that they agree under reduction.
The lifting of units proved above permits each adjustment. Full
faithfulness then gives a trivialisation on $\mathcal C$. Thus a sum
of classes whose terms tend to zero in the filtration converges, and
$\bigcap_m\mathcal K_m=0$.

Next consider a bundle on $\mathcal C_{m+1}$ with a chosen
trivialisation on $\mathcal C_m$. On each affine chart lift the chosen
generator to a section. It generates the lifted bundle since the
kernel of reduction is nilpotent, and a generator of a free module
of rank one at each stalk is a basis there. On the overlap the
transition is $1+2^m h$. Here $h$ is determined modulo two by
flatness, and multiplication of transitions adds these residues.
Changing the lifts adds a difference of functions from the two
charts to the residue of $h$. Changing the original trivialisation
has no further effect, since a global unit lifts. Conversely, if
the residue of $h$ is a difference of chart functions, multiplying
the two generators by the corresponding units of the form $1+2^m b$
kills the transition. Thus the kernel of the overlap calculation
on $\mathcal K_m$ is exactly $\mathcal K_{m+1}$. We obtain
\[
 \mathcal K_m/\mathcal K_{m+1}
 \ \simeq\ \mathcal V:=
 \frac{\mathcal R_{*,1}}{\mathcal R_{X,1}+\mathcal R_{u,1}}
 =\bigoplus_{i=1}^{7}\F_2\,[YX^{-i}].
\]
For surjectivity, lift any representative to a Laurent expression
$\widetilde h$ over $\Z_2$. The function $1+2^m\widetilde h$ is a
unit on every finite overlap because $2$ is nilpotent there. Gluing
with these compatible units gives a bundle on the model by the
inverse limit just established. The basis displayed above follows
by cancelling the pure Laurent terms and the terms $YX^j$ with
$j\ge0$ or $j\le-8$.

To compute the double, lift the chart generators one more level.
Squaring the transition gives
\[
 (1+2^mh)^2=1+2^{m+1}h+2^{2m}h^2.
\]
In particular, $2\mathcal K_m\subseteq\mathcal K_{m+1}$. The
induced map to the next quotient, in the coordinates $\mathcal V$,
is the identity for $m\ge2$. At $m=1$ it sends $[h]$ to $[h+h^2]$,
where $h$ now denotes the reduction modulo two. Write
$h=p(X)+Yq(X)$ with $p,q\in\F_2[X,X^{-1}]$. Then
$h^2=p(X)^2+\bar f(X)q(X)^2$, with $\bar f=f\bmod2$. This is a
pure Laurent polynomial, so its class in $\mathcal V$ vanishes.
Hence the map on successive quotients is always an isomorphism.

Finally, for $L\in\mathcal K_{m+1}$ set $\mathcal E_m=L$. Given
$\mathcal E_j\in\mathcal K_{j+1}$, the surjectivity on successive quotients
gives $\mathcal N_j\in\mathcal K_j$ such that
$\mathcal E_{j+1}=\mathcal E_j-2\mathcal N_j\in\mathcal K_{j+2}$. The sum
$\mathcal N=\sum_{j\ge m}\mathcal N_j$ belongs to $\mathcal K_m$ and satisfies $2\mathcal N=L$
by completeness and separatedness. This proves the reverse inclusion.
\end{proof}

\subsection{Comparing sections at different depths}
For $\tau_0\in2\Z_2$ let $u_0$ be the unique solution in $2\Z_2$
of $u_0=\tau_0^2G_0(u_0)$. Hensel's lemma applies at zero because
the derivative of $u-\tau_0^2G_0(u)$ is odd there. Put
\[
 P(\tau_0)=(u_0,\tau_0G_0(u_0)),\qquad
 \mathcal L(\tau_0)=[P(\tau_0)-\infty]\in\Pic(\mathcal C).
\]
The point is written in the $(u,v)$ chart. Each section passes
through the smooth point at infinity of the special fibre, so its
image is an effective Cartier divisor. In particular $P(0)=\infty$
and $\mathcal L(\tau_0)\in\mathcal K_1$. We need two estimates,
one for changes of parameter and one for the error made by replacing
doubling of a class with doubling of its parameter.

\begin{lem}\label{transition}
For $\tau_0,\tau_1\in2\Z_2$ and $k\ge1$, the congruence
$\tau_0\equiv\tau_1\bmod 2^k$ implies
$\mathcal L(\tau_0)-\mathcal L(\tau_1)\in\mathcal K_k$.
If $\tau_0\in 2^m\Z_2$ with $m\ge1$, then
\begin{equation}\label{doublingerror}
  2\mathcal L(\tau_0)-\mathcal L(2\tau_0)\in\mathcal K_{3m+1}.
\end{equation}
\end{lem}
\begin{proof}
Cover $\mathcal C_k$ by the $X$-chart and the part of the $u$-chart
on which $G_0(u)$ is invertible. This still covers the scheme since
$G_0(0)=1$. The reduced section is supported at infinity and on
the second open it is cut out by $\tau-\tau_0$. Indeed, imposing
$\tau=\tau_0$ in \eqref{parameter} gives the equation
\[
 u-\tau_0^2G_0(u)=(u-u_0)
 \left(1-\tau_0^2\frac{G_0(u)-G_0(u_0)}{u-u_0}\right)=0.
\]
The quotient is a polynomial and the parenthesis is a unit because
$\tau_0$ is nilpotent in $\mathcal S_k$. On the overlap $\tau$ is a unit,
as $\tau^2=u/G_0(u)$. The ratio of the equations for the two
sections $P(\tau_0)$ and $\infty$ is $1-\tau_0/\tau$.
Using this transition for the divisor class proves the congruence
assertion.

Now take $k=3m+1$. On the overlap we have
\[
 (1-\tau_0/\tau)^2
   =(1-2\tau_0/\tau)(1+\tau_0^2/\tau^2)
                            +2\tau_0^3/\tau^3 .
\]
The last term vanishes in $\mathcal S_k$. To trivialise the quadratic
factor, put $G_1(u)=(G_0(u)-1)/u\in\Z_2[u]$. By
\eqref{parameter} we have $\tau^{-2}=X+G_1(u)$. Since
$4m\ge3m+1$, the cross term vanishes in the factorisation
\[
 1+\tau_0^2/\tau^2=(1+\tau_0^2 X)(1+\tau_0^2G_1(u))
                     \qquad\text{on the overlap in }\mathcal C_k.
\]
The first factor extends to a unit on the $X$-chart and the second
to a unit on the other open. Rescaling the two local generators
therefore removes their product from the transition. This proves
\eqref{doublingerror}.
\end{proof}

For a parameter of valuation $\nu\ge1$ the comparison with a
parameter of valuation one requires $\nu-1$ doublings. The extra
power of two in \eqref{doublingerror} makes the resulting error
a multiple of $2^{\nu+1}$. This allows us to choose a quotient
of the error by $2^\nu$ with trivial Kummer image.

\begin{prop}\label{disc}
Let $P\in C(\Q_2)$ have $v_2(X(P))=-2\nu<0$ with $\nu$ a positive
integer. With $B_*$ as in Proposition~\ref{halfprop}, there are
$R\in J(\Q_2)$ and $\sigma\in\{1,-1\}$ such that
\begin{equation}\label{localdivision}
              [P-\infty]=2^\nu(\sigma B_*+2R).
\end{equation}
\end{prop}
\begin{proof}
For any negative valuation of $X(P)$ the monic term of $f$ has
strictly smallest valuation, so $2v_2(Y(P))=15v_2(X(P))$.
Thus the valuation of $X(P)$ is indeed even. Equations
\eqref{chart} and \eqref{parameter} give
\[
 v_2(u(P))=2\nu,\qquad v_2(v(P))=\nu,\qquad
 v_2(G_0(u(P)))=0,\qquad v_2(\tau(P))=\nu.
\]
Writing $\tau_0=\tau(P)$, Hensel uniqueness identifies $P$ with
the generic fibre of the section $P(\tau_0)$. Likewise
$\tau_*=\tau(P_*)$ has valuation one. The two units
$\tau_0/2^\nu$ and $\tau_*/2$ agree up to sign modulo four.
Choose $\sigma\in\{1,-1\}$ accordingly and set $\tau_1=\sigma\tau_*$.
Then
\[
             \tau_0\equiv 2^{\nu-1}\tau_1\pmod{2^{\nu+2}} .
\]

For $j\ge0$ put
$\mathcal F_j=2^j\mathcal L(\tau_1)-\mathcal L(2^j\tau_1)$.
We claim that $\mathcal F_j\in\mathcal K_{j+3}$. This holds for $\mathcal F_0=0$.
If it holds at $j$, write
\[
 \mathcal F_{j+1}=2\mathcal F_j+
    \bigl(2\mathcal L(2^j\tau_1)-\mathcal L(2^{j+1}\tau_1)\bigr).
\]
Lemma~\ref{filtration} puts the first term in $\mathcal K_{j+4}$.
Since $v_2(2^j\tau_1)=j+1$, Lemma~\ref{transition} puts the
parenthesis in $\mathcal K_{3j+4}\subseteq\mathcal K_{j+4}$.
This proves the claim. Taking $j=\nu-1$ and applying the parameter
congruence of Lemma~\ref{transition} now gives
\[
 \mathcal L(\tau_0)-2^{\nu-1}\mathcal L(\tau_1)
        \in\mathcal K_{\nu+2}=2^{\nu+1}\mathcal K_1 .
\]

Choose a preimage in $\mathcal K_1$ under multiplication by $2^{\nu+1}$
and restrict it to the generic fibre. Its restriction has degree zero
because its $2^{\nu+1}$-fold multiple has degree zero. Denote the
resulting class by $R\in J(\Q_2)$. The sections with parameters
$\tau_*$ and $-\tau_*$ are interchanged by the involution.
Writing $\iota$ for that involution, we have
$\operatorname{div}(X-X_*)=P_*+\iota(P_*)-2\infty$ on the generic
fibre. Hence $\mathcal L(\tau_1)$ restricts to
$\sigma[P_*-\infty]=2\sigma B_*$ by \eqref{halfclaim}. Restricting
the displayed difference gives \eqref{localdivision}.
\end{proof}

\subsection{Successive rational halves}
Equation \eqref{localdivision} specifies a local quotient. A rational
half of a given rational class may differ from the chosen local
half by an element of $J(\Q_2)[2]$. We use the two separate
independence statements of Proposition~\ref{separate} to control
this ambiguity before the last division and at the last division.

\begin{prop}\label{negative}
Neither curve has an affine rational point with $v_2(X)<0$.
\end{prop}
\begin{proof}
Suppose that $P$ is such a point. In the notation of
Proposition~\ref{disc} write $B_{\mathrm{loc}}=\sigma B_*+2R$. Then
$A_0=[P-\infty]\in J(\Q)$ has image $2^\nu B_{\mathrm{loc}}$ in
$J(\Q_2)$. Identify rational classes with their images locally.
Recall that $G$ contains the vectors $\Lambda(A)$ of all rational
classes by \eqref{globalbound}, and $T$ is the image of the local
$2$-torsion under $\Lambda$.

Assume that $0\le j<\nu$ and $A_j\in J(\Q)$ satisfies
$A_j=2^{\nu-j}B_{\mathrm{loc}}$ locally. This is a local double, so
Proposition~\ref{separate} gives $A_{j+1}\in J(\Q)$ with
$2A_{j+1}=A_j$. Subtraction of two local halves gives
\[
 A_{j+1}=2^{\nu-j-1}B_{\mathrm{loc}}+T'_j,\qquad T'_j\in J(\Q_2)[2].
\]
If $j+1<\nu$, the first summand is still a double. Consequently
$\Lambda(A_{j+1})=\Lambda(T'_j)\in G\cap T=0$. The local
$2$-torsion and its image both have dimension two, so $\Lambda$
is injective on that torsion and $T'_j=0$. This gives precisely
the equality needed to continue the induction.

At $j+1=\nu$ the same formula yields
$\Lambda(A_\nu)=\Lambda(B_*)+\Lambda(T'_{\nu-1})$ because the target
has exponent two. It follows that $\Lambda(B_*)\in G+T$, contrary
to Proposition~\ref{separate}. When $\nu=1$ this contradiction occurs
at the first division. Thus every positive depth is excluded.
\end{proof}

\section{Rational points and the Fermat equation}\label{finish}
The two applications of Proposition~\ref{negative} have different
requirements. A rational point on one of the curves may have integral
$2$-adic abscissa, so we first test those residue classes. In the
Fermat equation, \eqref{neg} already puts every point obtained from
$b\ne0$ in the disc at infinity. For that application it remains to
recover the integer parameters when $b=0$.

\subsection{The integral residue classes}
On the integral chart, the irreducible quintics in \eqref{factors}
make every difference $X-\vartheta_i$ a unit. This lets us compute
the image of an entire residue class from a single representative.

\begin{proof}[Proof of Theorem~\ref{B}]
By \sref{field}, the curves have genus seven and each has one rational
point above infinity. Suppose that $P=(X,Y)$ is an affine rational
point. Proposition~\ref{negative} gives $X\in\Z_2$. Since the reduction
of $f$ has no root in $\F_2$, we have $v_2(f(X))=0$ and hence
$Y\in\Z_2^\times$. In particular $f(X)\equiv1\bmod8$. Evaluating the
product of the three factors in \eqref{factors} gives
\[
\begin{array}{@{}c|rrrrrrrr@{}}
X\bmod8 &0&1&2&3&4&5&6&7\\
\hline
f_+(X)\bmod8&3&3&5&7&7&3&1&7\\
f_-(X)\bmod8&5&5&7&1&1&5&3&1
\end{array}
\]
Thus $X\equiv6\bmod8$ on $C_+$, and $X\equiv3,4$ or $7\bmod8$ on
$C_-$. Write $c$ for this residue representative. By \eqref{closedpointnorm} with degree one and Lemma~\ref{bits},
\[
   \Lambda([P-\infty])=\lambda(X-\theta)=\lambda(c-\theta).
\]
Indeed $X-\vartheta_i$ and $c-\vartheta_i$ agree modulo $8R_i$ for
each $i$. For clarity, the next table gives the three six-bit blocks
of \eqref{bmap} in order, their combined value, and a vector to pair
with that value. A block triple $(b_1,b_2,b_3)$ encodes
$b_1+64b_2+64^2b_3$.
\begin{equation}\label{integral}
\begin{array}{@{}cccrr@{}}
\toprule
\text{curve}&c&\text{blocks}&\lambda(c-\theta)&\text{separating vector}\\
\midrule
 C_+&6&(51,53,22)&93555&2586\\
 C_-&3&(21,10,28)&115349&18533\\
 C_-&4&(32,0,32)&131104&18533\\
 C_-&7&(53,42,28)&117429&18533\\
\bottomrule
\end{array}
\end{equation}
The numbers of common set bits of $2586$ with the seven plus vectors
in \eqref{unitvectors} are $2,4,2,2,2,2,2$. For $18533$ with the
seven minus vectors they are $4,4,2,4,2,2,2$. Both linear forms
therefore vanish on the relevant space $G$. In the four rows of
\eqref{integral} the corresponding counts for the last two columns
are $3,3,1,5$, all odd. Consequently none of the four point classes
has image in $G$. This contradicts \eqref{globalbound} and completes
the determination of both rational point sets.
\end{proof}

\subsection{Recovering the integer triples}
The change of variables \eqref{point} divides by $b$. We now track
exactly which rows can survive when that change of variables is
unavailable.

\begin{proof}[Proof of Theorem~\ref{A}]
Let $(x,y,w)$ be a primitive solution with $xyw\ne0$ and set
$z=w^3$, $W=w^{31}$. Use Proposition~\ref{six} and Lemma~\ref{tt}
with the same comparison curve and twist at every prime. By
Proposition~\ref{first} neither orientation of $(\pone)$ can occur.
In the second family $v_2(V_2)=1$ whereas $v_2(W)=31v_2(w)$, so that
$W=U_2$. The two orientations of the third family and this choice
in the second give precisely \eqref{rows}.

Lemma~\ref{small} restricts the labels for these three rows.
Lemma~\ref{unit} supplies a single exponent modulo $31$ for the
chosen parameters. Intersecting the local possibilities as in
Proposition~\ref{indices} and excluding the index $15$ by
Lemma~\ref{exception} gives the five lines of \eqref{coeftable}.
For $b\ne0$, Proposition~\ref{sq} gives $U(a,b)=e^2$ on the first
two lines or $V(a,b)=31e^2$ on the other three. In either case
Corollary~\ref{forcedpoint} gives a rational point with
$v_2(X)=-2-2v_2(b)<0$, contradicting Proposition~\ref{negative}.

Now let $b=0$. The three lines with coefficient $bV$ are impossible
because their right sides are nonzero. On the other two lines,
$\gcd(a,b)=1$ gives $|a|=1$ and Proposition~\ref{sq} gives $a>0$.
Thus $a=1$ and $aU(a,0)=1$. In $(\pthree)$ this would say
$2t^2=1$. In $(\ptwo)$ the index is $0$, so that \eqref{unitid}
becomes
\[
             (s-t)^2+2st\sqrt3=1 .
\]
Comparison of the two coefficients gives $st=0$ and $(s-t)^2=1$.
The only parameter pairs are $(\pm1,0)$ and $(0,\pm1)$.
In both cases $U_2=1$ and $V_2=2$, while $X_2$ is respectively
$3$ and $-3$. We get $w^{31}=1$, hence $w=1$, and $y=-2$.
The two signs of $x$ both give primitive triples since $9-8=1$.
Finally, every integer cube has a unique integer cube root, and
$w$ and $w^3$ have the same prime divisors. This also proves the
equivalent assertion at exponent $31$.
\end{proof}

\subsection{A criterion using six primes}
For the label $\cl{864b1}$, one can isolate the exact local
comparisons needed in the proof. For a reference curve $E$ and a
prime $q\nmid186$, say that the \emph{squared test} holds if
\[
\begin{cases}
 a_q(E)^2\equiv(q+1)^2\pmod{31} & \text{when }q\mid z,\\
 \mathcal T_q(x,y)^2\equiv a_q(E)^2\pmod{31} & \text{when }q\nmid z .
\end{cases}
\]
We prove the implication directly so that the tests may be used
without a classification of the possible residual representations.

\begin{cor}\label{sixprimes}
Let $x^2+y^3=z^{31}$ be primitive with $xyz\ne0$, and suppose
$z$ is an odd cube with $z\equiv1\bmod3$. Assume the squared tests
for $E=\cl{864b1}$ at
\[
                       5,\ 311,\ 373,\ 683,\ 1427,\ 1489 .
\]
Then $(x,y,z)=(\pm3,-2,1)$. These six tests suffice as modular input.
\end{cor}
\begin{proof}
Write $z=w^3$ and set $W=w^{31}$. Then $W$ is odd and
$W\equiv z\equiv1\bmod3$. The bases $V_1$ and $V_2$ are even, and
the orientation $(\qthree)$ gives $W\equiv-1\bmod3$ by \eqref{norm}.
We must still exclude $W=U_1$.

At $5$ the formula \eqref{reftrace} gives $a_5(E)=2$. Since
$6^2\not\equiv2^2\bmod31$, the squared test forces $5\nmid z$ and
hence $5\nmid W$. If $W=U_1=s(s^3+8t^3)$, then $5\nmid s$.
Scale the parameters modulo $5$ to $s=1$, which preserves the trace
by \sref{mod}. The condition $1+8t^3\ne0$ leaves just four values.
Substitution in the first family and \eqref{trace} gives
\[
\begin{array}{@{}c|rrrr@{}}
 t&0&1&3&4\\ \hline
 X_1\bmod5&1&3&4&3\\
 -V_1\bmod5&0&0&3&2\\
 \mathcal T_5(X_1,-V_1)&0&0&3&-3
\end{array}
\]
Both signs of $x$ give the same squared traces, none equal to
$4\bmod31$. This excludes $U_1$.

For the last five primes we have $(q+1)^2\equiv4\bmod31$, whereas
the squared reference traces are $14,2,18,14,28$ modulo $31$ in the
stated order. Thus none divides $W$. The $\cl{864b1}$ calculation
of \sref{sieve} uses just the squared tests at these primes. It leaves
$i=0$ in $(\ptwo)$ and $i=1$ in $(\pthree)$. The first two lines of
\eqref{coeftable} now apply. If $b\ne0$ the resulting point on $C_+$
violates Proposition~\ref{negative}. If $b=0$, the coefficient
calculation above gives $(s,t)=(\pm1,0)$ or $(0,\pm1)$ in $(\ptwo)$,
so $z=1$, $y=-2$ and $x=\pm3$.
\end{proof}

\subsection{Multiples of the exponent and zero entries}
The exponent reduction retains the support of the last entry. Its
only effect on the list of solutions is the choice of an integer root
of $1$.

\begin{cor}\label{multiples}
For every integer $d\ge1$, the primitive solutions of
$x^2+y^3=u^{93d}$ with $xyu\ne0$ are $(\pm3,-2,1)$ for odd $d$.
For even $d$ the list is $(\pm3,-2,\pm1)$ with independent signs.
\end{cor}
\begin{proof}
Set $w=u^d$. A prime divides $u$ if and only if it divides $w$,
so $(x,y,w)$ is primitive with nonzero entries. Theorem~\ref{A} gives
$x=\pm3$, $y=-2$ and $u^d=1$. Over $\Z$ this forces $|u|=1$, and
$u=-1$ works exactly when $d$ is even. Each listed triple satisfies
the equation and has greatest common divisor one.
\end{proof}

\begin{rem}
At exponent $93$, two zero entries force the third to be zero, which
violates primitivity. With one zero entry the remaining absolute
values have equal positive powers and are coprime, so both are one.
If $x=0$, the odd powers give $y=w$. If $y=0$, we have $w=1$.
If $w=0$, we have $y=-1$. The additional primitive triples are
therefore $(0,1,1)$, $(0,-1,-1)$, $(\pm1,0,1)$ and $(\pm1,-1,0)$.
\end{rem}

\section{The exact 2-Selmer groups}\label{selmer}
The seven unit classes in \eqref{globalbound} give a common upper
bound for the two Selmer dimensions. To obtain exact values we show
that the real and odd local conditions hold on the entire candidate
space, then determine the full Kummer image at $2$. This computation
uses the unit and torsion vectors of \sref{binary} and is independent
of the division argument of \sref{division}.

\subsection{All places other than two}
Fix either sign and put $\mathcal I_2=\Lambda(J(\Q_2))$, a subspace
of $\F_2^{18}$. The global candidates have local vectors in $G$.
We first justify both inclusions in the intersection formula.

\begin{lem}\label{oddlocal}
Every element of $\mathcal U_\pm$ belongs to the local Kummer image
at the real place and at every odd prime. Localisation at $2$ followed
by $\lambda$ induces an isomorphism
\begin{equation}\label{intersection}
           \Sel_2(J/\Q)\ \xrightarrow{\ \sim\ }\ G\cap\mathcal I_2 .
\end{equation}
\end{lem}
\begin{proof}
At the real place the square class of each component is determined
by its sign. The intervals of \sref{global} realise the vectors in
\eqref{signpairs} as differences of point images. All their sums
therefore belong to the real Kummer image.

For a finite extension of $\Q_\ell$ with $\ell$ odd, a square class
is determined by its valuation modulo two and the square class of
its unit part in the residue field. Indeed, reduction on units is
surjective and every principal unit is a square by Hensel's lemma
at $1$. The residue field has cyclic multiplicative group of even
order. Thus the unit classes have dimension one, and the full
square-class group has dimension two.

At $\ell=3,31$, the splitting calculation in Lemma~\ref{vals} gives
a single field $M_{\Q_\ell}$ of degree fifteen. The composite of
scalar inclusion and norm on square classes is the map
$[v]\mapsto[v^{15}]=[v]$. The norm is therefore surjective between
two spaces of dimension two. Its kernel $\mathcal H_{\Q_\ell}$ is
zero, so the local condition is automatic.

At any other odd prime $\ell$, let $m$ be the number of factors in
the product of fields $M_{\Q_\ell}$. The space of componentwise unit
classes has dimension $m$. On units the same scalar calculation
makes the norm surjective onto a one-dimensional space. The subspace
of unit classes of square norm thus has dimension $m-1$.
The valuation argument in Lemma~\ref{vals} puts the local Kummer image
inside this subspace. Its dimension is $m-1$ by the Kummer injection
and \cite[Lemma~4.4(1)]{Stoll}. Equality follows. Each candidate in
$\mathcal U_\pm$ is represented by a unit of norm $+1$, so it meets
this condition.

By \eqref{globalbound}, every Selmer class belongs to $\mathcal U_\pm$.
Its vector at $2$ belongs to $\mathcal I_2$ by the Selmer condition,
and the map on $\mathcal U_\pm$ is injective by the seven independent
unit vectors in Proposition~\ref{separate}. Conversely, a vector in
$G\cap\mathcal I_2$ comes from a unique class in $\mathcal U_\pm$
and also from a local divisor class. The latter has a unit
representative for its Kummer image by Lemma~\ref{vals}. Since
Lemma~\ref{bits} distinguishes unit square classes, the two classes
agree in $\mathcal H_{\Q_2}$. The global class satisfies all the
other local conditions by the preceding paragraphs, so it lies in
the Selmer group by \cite[Proposition~4.2]{Stoll}.
\end{proof}

\subsection{Seven closed points for each sign}
The factorisation \eqref{factors} has three irreducible factors.
By \cite[Lemma~4.4(1)]{Stoll} and the injectivity in Lemma~\ref{bits},
\[
     \dim\mathcal I_2=\dim J(\Q_2)/2J(\Q_2)=3-1+7=9 .
\]
The two classes $T_1,T_2$ provide two independent vectors. We obtain
the remaining seven from closed points of degree at most four. Once
independence is checked, the dimension formula proves completeness.

For each sign and row $j$ in the following table, a string
$d_0\ldots d_{k-1}$ in column $h$ denotes the monic polynomial
$h(X)=X^k+\sum_{i=0}^{k-1}d_iX^i$. The string in column $y_0$ lists
the coefficients in the same order, with no added leading term.
The vector column gives $\lambda((-1)^k h(\theta))$. We justify
its interpretation as a point contribution below.
\begin{equation}\label{witness}
\begin{array}{@{}c|ccr|ccr@{}}
\toprule
 &\multicolumn{3}{c|}{C_+}&\multicolumn{3}{c}{C_-}\\
 j& h&y_0&\text{vector}& h&y_0&\text{vector}\\
\midrule
1&2&1&93555&4&1&131104\\
2&301&112&250939&1&1&117429\\
3&305&132&121915&5&1&115349\\
4&330&111&121322&11&10&106639\\
5&734&131&252362&33&12&216923\\
6&1003&2130&126753&321&132&97202\\
7&1335&1212&220439&1120&1002&62351\\
\bottomrule
\end{array}
\end{equation}

For each entry of degree $k>1$, reduction of $h$ modulo $2$ gives
no linear factor. In degree four, division also excludes
$X^2+X+1$, the only irreducible quadratic over $\F_2$. Thus all
fourteen polynomials are irreducible modulo $2$. Each $y_0$ has
degree less than $k$ and at least one odd coefficient. Reducing the
product in \eqref{factors} and $y_0^2$ by $X^k=-\sum_{i<k}d_iX^i$
modulo $8$ gives
\begin{equation}\label{Henselw}
                  y_0^2\equiv f(X)\pmod{8,h(X)} .
\end{equation}
For example, the second plus row gives $h=X^3+X^2+3$ and
$y_0=1+X+2X^2$. Both remainders are $1+6X+5X^2$.

Let $K_h=\Q_2[X]/(h)$ and let $\alpha$ be the class of $X$.
The separable irreducible reduction makes $K_h$ unramified of
degree $k$, with residue field $\F_{2^k}$. For the polynomial
$Y^2-f(\alpha)$, the value at the unit $y_0(\alpha)$ has valuation
at least three by \eqref{Henselw}, while the derivative has valuation
one. The strict inequality $3>2\cdot1$ gives a root $\beta$ in
$K_h$ by \cite[Theorem~7.32]{MilneANT}. The point $(\alpha,\beta)$ has degree
exactly $k$ because its first coordinate generates $K_h$.
Let $\Xi_j$ be the class over $\Q_2$ of the sum of its conjugates
minus $k\infty$, for the sign under consideration. The divisor
formula of \cite[\S6, pp.~267--268]{Stoll} gives
\[
 \delta_{\Q_2}(\Xi_j)
    =\prod_{\tau:K_h\hookrightarrow\overline{\Q_2}}
       (\tau(\alpha)-\theta)
    =(-1)^k h(\theta)\pmod{M_{\Q_2}^{\times2}},
\]
where the embeddings fix $\Q_2$. This value is independent of the
choice of square root. Each $h(\vartheta_i)$ is a unit, since a
monic polynomial of degree at most four cannot vanish at an element
of degree five over $\F_2$ after reduction.

For instance, for $h=X^3+X^2+3$ on $C_+$ the component norms of
$-h(\vartheta_i)$ are $5,1,5\bmod8$. In the first component, its
$31$st power has coefficient vector $(7,6,0,2,2)\bmod8$. The five
initial bits in \eqref{bmap} are $(1,1,0,1,1)$, and the norm
contributes $1$, giving the block $59$. The three blocks are
$59,16,61$, whose combined value is
$59+64\cdot16+64^2\cdot61=250939$ as in \eqref{witness}.

\subsection{The intersections and the rank bounds}
All input vectors now appear in \eqref{unitvectors},
\eqref{localvectors} and \eqref{witness}. We give both a dimension
calculation and explicit bases of the intersections to make the
global and local identifications verifiable separately.

\begin{proof}[Proof of Theorem~\ref{C}]
Process the vectors $\Lambda(T_1),\Lambda(T_2),\Lambda(\Xi_1),\ldots,
\Lambda(\Xi_7)$, followed by the seven vectors $\lambda(u_{\pm,j})$
in increasing order of $j$. For a nonzero row, take the largest
index of a nonzero bit, starting the numbering at zero. If that
index already has a stored row, add it to the current row and
repeat. Otherwise store the new row at that index. Each addition
strictly decreases the largest index. The pivot positions, in order
of processing, are as follows, with a dash for a row reduced to zero.
\[
\begin{array}{@{}c|rrrrrrrrr|rrrrrrr@{}}
\toprule
 &\multicolumn{9}{c|}{\text{local rows}}&
 \multicolumn{7}{c}{\text{global rows}}\\
\midrule
 +&17&15&16&14&12&10&11&13&9&8&2&3&-&-&-&-\\
 -&17&16&14&15&11&12&9&13&10&8&7&6&-&4&-&-\\
\bottomrule
\end{array}
\]
All nine local rows are independent and therefore span
$\mathcal I_2$. The global rows add three new pivots for $C_+$
and four for $C_-$. In particular $\dim(G+\mathcal I_2)$ equals
$12$ and $13$, respectively. Lemma~\ref{oddlocal} and $\dim G=7$
now give
\[
 \dim\Sel_2(J/\Q)=7+9-\dim(G+\mathcal I_2)
 = \begin{cases}4 & \text{for } C_+,\\
                 3 & \text{for } C_-.
   \end{cases}
\]

For an explicit basis, encode a subset of rows by the sum of
$2^{i-1}$ over the selected row numbers $i$, numbering the global
and local lists separately from one. The following pairs of masks
select sums with the indicated common vector.
\[
\begin{array}{@{}c|rrr@{\qquad}c|rrr@{}}
\toprule
&\text{global}&\text{local}&\text{vector}
&&\text{global}&\text{local}&\text{vector}\\
\midrule
+&8&181&203588&-&14&32&106639\\
+&21&348&254382&-&39&262&33040\\
+&35&198&28385&-&66&5&77351\\
+&69&13&75151&&&&\\
\bottomrule
\end{array}
\]
For example, the minus mask $14$ selects the second, third and
fourth unit vectors. Their bitwise exclusive or is
$169829\mathbin{\oplus}25739\mathbin{\oplus}217953=106639$.
The local mask $32$ selects the sixth row, namely $\Lambda(\Xi_4)$,
which gives the same integer. For each sign the global masks have
distinct highest nonzero bits, so they are independent. Since the
global unit vectors are independent, the common vectors are as well.
Their numbers equal the dimensions just proved. As a separate check,
the sums selected by the local masks $210$ and $24$ recover
$\Lambda(B_*)$ for the plus and minus signs, respectively.

Finally, irreducibility in Proposition~\ref{rootfield} gives
$J(\Q)[2]=0$ by \cite[Lemma~4.3(3)]{Stoll}. By the Mordell--Weil
theorem $J(\Q)$ is finitely generated. Its finite torsion subgroup
has odd order and hence is mapped bijectively to itself by doubling.
Consequently $\dim J(\Q)/2J(\Q)=\rank J(\Q)$. The injection in
\eqref{globalbound} bounds these ranks by $4$ and $3$, respectively.
By the rank identity in \cite[p.~245, (1.1)]{Stoll}, equality in
either bound is equivalent to vanishing of the $2$-torsion of the
corresponding Tate--Shafarevich group. No such vanishing is assumed.
\end{proof}

\section{Conclusions}\label{conclusions}
The two descriptions of a primitive triple play different roles.
The modular comparison singles out unit exponents for which a
coefficient of a $31$st power is a square or twice a square.
The quartic parametrisation then identifies the denominator of the
point on $C_+$ or $C_-$. Its $2$-adic valuation forces the point into
the one disc where the successive division argument applies. The only
parameters for which the denominator vanishes give $(\pm3,-2,1)$.

The argument at infinity separates two issues that also arise in
other descents. A calculation on the special fibre determines whether
the first doubling map on the Picard filtration is onto. A finite
linear test on each Jacobian determines whether torsion can change
the obstruction after division. Here the first issue is settled by the
Laurent expansion in Lemma~\ref{filtration}, and the second by the
two separating vectors in \eqref{localvectors}. The remaining four
integral residue classes can be tested without any division.

The rank bounds in Theorem~\ref{C} leave open whether all the exhibited
Selmer classes come from rational divisors. The other limitation concerns
the exponent. If $z$ is not an integer cube, the substitution $z=w^3$
in \eqref{two} is unavailable. Theorem~\ref{A} therefore gives no
classification of such triples at exponent $31$.

\section{Code and reproducibility}\label{code}
The companion software, \emph{Finite certificates for the generalized
Fermat equation of signature $(2,3,93)$}, version~1.0.0, has the
Zenodo identifier \doi{10.5281/zenodo.25225258}. The archive contains
three verification programs, a driver, pinned dependencies, reference
outputs and a SHA-256 manifest. All computations use exact arithmetic.

\subsection{Running the checks}
We tested the archive with Python~3.12.16, SymPy~1.14.0 \cite{SymPy} and
mpmath~1.3.0. In the unpacked directory, with a Python environment
active, install the dependencies once and run the driver.
\begin{quote}
\noindent\code{python3 -m pip install -r requirements.txt}\\
\code{python3 replay.py}
\end{quote}
The driver runs each program in a separate process and compares its
output line by line with the corresponding file in \code{expected/}.
A failed arithmetic check or a difference from
the archived output terminates the run with a nonzero exit status.
The checks remain active under \code{python3 -O replay.py}. Once the
dependencies are installed, the computation runs offline.

\subsection{What each program verifies}
The first computation works entirely in the integers and finite fields.
The other two share the arithmetic of the three local factors, while
the final check of their intersection uses direct square tests.

\smallskip\noindent\textbf{Traces and unit exponents.}
The program \code{verify_traces.py} checks the polynomial identities
of \S\S\ref{quartic}--\ref{binom}, the two orientations of the first
family, the small-prime exclusions, and all intersections of
Proposition~\ref{indices}. It recomputes the character sums for the
six given models, checks the multiplicative alternative and verifies
the translation between $(\ptwo)$ and $(\pthree)$ at each projective
pair. It also checks the coefficient congruences modulo $31^2$
and the six-prime calculation in Corollary~\ref{sixprimes}.

\smallskip\noindent\textbf{Global and local square classes.}
The program \code{verify_descent.py} constructs both polynomials
from \eqref{fplus} and \eqref{fminus}, checks the root-field identities
and signatures, and lifts the three quintic factors in their specified
order. It computes \eqref{lift}--\eqref{Hlist} in finite precision,
checking the characteristic polynomial by resultants at sixteen
integers. It verifies the integral form
$4f=(2V_*)^2+(4X-1)H^2$ of \eqref{splitidentity} modulo $64$,
then computes the vectors and separating forms of \sref{binary}.

\smallskip\noindent\textbf{Rational points and Selmer intersections.}
The program \code{verify_selmer.py} computes the four rows of
\eqref{integral} and verifies all fourteen witnesses in \eqref{witness}.
It checks the pivots and the matched masks in the proof of
Theorem~\ref{C}. A second computation compares the $128$ products
of global units and the $512$ local products by square classes modulo
$8$ in each quintic ring. For a unit, its square modulo $8$ depends
only on the root modulo $4$, and a square root modulo $8$ lifts
by Hensel's inequality. This gives a check independent of the
characters in \eqref{bmap}. It also excludes the four translates of
the chosen half by local $2$-torsion from the global candidate space.

\subsection{Mathematical inputs and provenance}
The modular reduction, the completeness of the parametrisation,
the class number and the descent theorems are mathematical inputs.
The extension from one local half to all depths is proved in
\sref{division}. No height cutoff occurs in the proof.

OpenAI ChatGPT and Codex assisted with proof development, literature
checks, programming, execution of the finite calculations and preparation
of the manuscript. Parallel AI agents examined separate arguments and
their numerical certificates. The integer-cube argument also forms part of a wider study of signature $(2,3,31)$. The verification programs cover the finite
calculations. Independent mathematical review remains pending.

\end{document}